\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={One sparse set of denominators for all number fields},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries One sparse set of denominators for all number fields}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct one recursive set of rational primes that
works simultaneously in all number fields.
After inverting these primes, two rational witnesses count
computable enumerations on rational inputs and reject the
other inputs.
A polynomial injection and descent give a count-preserving
conversion of integer polynomial systems to one equation
with one more witness than the degree of the field.
The proof interpolates norms at several translates, applies
a finite-rank unit theorem and excludes nonrational roots
by Hilbert irreducibility.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}
A choice of primes that stay inert in a number field can keep
certain unit solutions rational. This condition is unavailable
even for \(\Q(\sqrt2,\sqrt3)\). Its Galois group has order
four and no element of order four. We give a construction
that also works when every inverted prime splits completely
in this field.

\subsection{Background}
Poonen~\cite{Poonen03} used selected primes to construct
large subrings of \(\Q\) with undecidable Hilbert's tenth
problem. The work of Koymans and Pagano~\cite{KP22}
addresses finitely generated rings and that of Burungale
and Bhargava~\cite{BB22} addresses whole number fields.
Our primes are sparse, and we ask for the exact number of
solutions of one equation with few witnesses.
For simultaneous prime values we use Tao and
Ter\"av\"ainen~\cite{TT36} and the Frobenius refinement
of Frei and Tinkov\'a~\cite{FT50}. The critical step is
to separate the finitely many old exceptions in each field
from any possible new ones. This step uses unit equations
and a thin set estimate, not an inertness assumption.

\subsection{Main result}
\begin{definition}
For a set \(S\) of rational primes let \(R=\Z[S^{-1}]\)
and \(A_K=\mathcal O_K[S^{-1}]\). A count is the cardinality
of the set of distinct witness tuples, possibly infinite.
\end{definition}
\begin{restated}{th:fields88}
One sparse recursive \(S\) suffices for all number fields
\(K\) to preserve the solution counts of integer polynomial
systems over \(A_K\) using a single integer equation in
\([K:\Q]+1\) witnesses. Each computably enumerable subset
of \(R^r\) has a two-witness definition in \(A_K\) rejecting
every input outside \(R^r\).
\end{restated}
For the biquadratic example the count is \(4+1=5\) for
arbitrary algebraic arguments, and \(2+1=3\) on each
quadratic subfield. To see why many translates help, take
two conjugates \(u\pm v\sqrt2\). The norm polynomial is
\(P(Z)=Z^2-2uZ+u^2-2v^2\), so
\(2u=1+P(0)-P(1)\). Additional values test the same
polynomial at further nodes.

\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=large]
  x\in K\arrow[r,mapsto]&N_{K/\Q}(Z-x)\arrow[d]\\
  \text{new rational values}\arrow[r,hook]&
  \text{specialised roots}
\end{tikzcd}
\caption{The norm records the translates in rational
coordinates. A thin set estimate excludes new roots
of nonlinear factors.}
\label{fig:common88}
\end{figure}
Figure~\ref{fig:common88} shows the step replacing inertness.
We first give the construction for rational inputs, the
earlier argument with inert primes and the counting
procedure. The final section proves the common-support
theorem. For the different construction with separate
sets of prime ideals in each field see~\cite[Sections 475--476]{Full56}.

\section[Two witnesses at rational inputs]{Two witnesses for all enumerable relations on one subring of the rationals}
\label{sec:unit86}

The input to our polynomial can be any tuple in the ring.
In particular a definition of a subset of \(\Z\) has to
reject the extra inputs provided by localisation.
For a set of primes \(S\) write \(R_S=\Z[1/p:p\in S]\).
Use an effective enumeration of programs and let \(W_i(\mathbf t)\)
be the set of distinct natural numbers printed by program \(i\)
on input a finite tuple of reduced rational fractions with
positive denominators.

\begin{theorem}\label{th:unit86}
For any computable nondecreasing unbounded function
\(b:\mathbb N\to\mathbb N\) one can construct a recursive
set \(S\) of primes greater than \(120\), all three modulo
four, such that
\[
       \#(S\cap[1,x])\le b(x)\quad(x\in\mathbb N),
       \qquad \sum_{p\in S}p^{-\eta}<\infty\quad(\eta>0).
\]
Put \(R=R_S\). For every \(k\ge2,\ r\ge1,\ i\ge0\) there
is an explicit polynomial \(F_{k,r,i}\) with integer
coefficients, in \(r\) arguments and \(k\) witnesses,
independent of \(b\).
For every ring \(R\subseteq D\subseteq R[\mathrm i]\),
where \(\mathrm i^2=-1\), and all \(\mathbf t\in D^r\),
\[
 \#\{\mathbf z\in D^k:F_{k,r,i}(\mathbf t,\mathbf z)=0\}
   =
 \begin{cases}
     \# W_i(\mathbf t)&\text{if }\mathbf t\in R^r,\\
     0&\text{otherwise}.
 \end{cases}
\]
All witnesses belong to \(R\).
For inputs in \(R^r\) the hypersurface in the
witnesses is smooth, geometrically integral and rational
of degree \(2k-1+r\). No nonconstant morphism from the
affine line to it exists over an algebraic closure.
Every infinite subset of its \(R\)-points is Zariski dense.
\end{theorem}

\begin{corollary}\label{cor:unit86}
On this ring every computably enumerable subset of \(R^r\)
has a definition with two witnesses and at most one
witness tuple per input. Two is optimal even for subsets
of the nonnegative integers, viewed as subsets of \(R\).
One polynomial for each \(r\) suffices if a program index
is supplied as one more free argument.
In particular \(\Z^r\) has such a two-witness definition
in every indicated \(D\), with uniqueness.
For one free argument the degrees in two, three and four
witnesses are respectively four, six and eight.
\end{corollary}
\begin{proof}
Run the enumeration until the given tuple appears and then
print just zero. For the uniform form make the first argument
the program index and use a universal interpreter, rejecting
indices outside \(\mathbb N\). To define \(\Z^r\), test the
denominators. For one witness at integer inputs, one can
factor the specialised polynomial over \(\Q\) and test the
rational roots for membership in \(R\), treating the zero
polynomial separately. This decides the set, which is
impossible for a computably enumerable complete set.
The same argument over \(\Q(\mathrm i)\) works for
\(R[\mathrm i]\).
\end{proof}

\subsection{The polynomial}

Put \(m=k-1\) and \(\Delta=120\).
Use integer weights \(c_1,\ldots,c_m\) of sum one.
For odd \(m\) use \(1\) followed by pairs \(1,-1\),
and for even \(m\) use \(2,-1\) followed by pairs \(1,-1\).
Let \(L_j=L(k,r,i,j)\) be distinct positive integers,
injective in the four entries with a computable inverse
on a decidable image, for instance an iterated Cantor
pairing plus one. Put
\[
 \begin{split}
 M&=2(2m+r+2),\quad \lambda_h=M^h,\qquad
 C_h(t_h)=17\cdot5^{\lambda_h}(1+10t_h)^2\quad(1\le h\le r),\\
 B(\mathbf t)&=\prod_{h=1}^r(1+C_h(t_h)^2),\\
 x_j&=1+3B(\mathbf t)5^{L_j}(1+5Z_j)\quad(1\le j\le m),\\
 w&=\sum_{j=1}^m c_j x_j,\qquad Y_h=1+C_h(t_h)(w-1).
 \end{split}
\]
Use the single equation
\begin{equation}\label{eq:unit86}
 F_{k,r,i}(\mathbf t,\mathbf Z,V)=
       V\prod_{j=1}^m x_j(x_j-\Delta)\prod_{h=1}^r Y_h-1=0 .
\end{equation}
Each factor must be a unit. For inputs in \(R_S\)
one has \(v_5(C_h)=\lambda_h\), and \(C_h\) is a unit
at two. Each \(C_h\) is positive and determines \(t_h\)
uniquely in \(R_S\), since opposite values of \(1+10t_h\)
cannot both reduce to one at five. The \(\lambda_h\)
separate the different positions.

At such inputs the \(x_j\) are invertible affine
changes of coordinates over \(\Q\). The equation is
a graph over the complement of the displayed hyperplanes.
This proves the geometric assertions except for density.
Each \(x_j\) along a polynomial curve is a polynomial
unit and hence constant. The degree follows by multiplication.

\begin{lemma}\label{lem:gaussian86}
For any set \(S\) of primes greater than \(120\) that
are three modulo four, every solution of \eqref{eq:unit86}
over \(R_S[\mathrm i]\), including its inputs, belongs
to \(R_S\).
\end{lemma}
\begin{proof}
An inverted prime stays prime in \(\Z[\mathrm i]\),
so each unit is a rational unit times a fourth root of
unity. A unit congruent to one modulo three is rational.
This applies first to each \(x_j\), and then to each \(Y_h\).
At five use the ideal \(5R_S[\mathrm i]\).
Here \(B\equiv1\bmod5\), and after division of \(w-1\)
by \(5^{\min L_j}\) the term of smallest exponent is
\(3c_j\bmod5\), a unit. Thus \(w\ne1\).
It follows that every \(C_h\) is rational.
A Gaussian rational with rational square is real or
purely imaginary. The real part of \(1+10t_h\) cannot
be zero since \(1/10\notin R_S\). Thus all inputs are
rational. Now \(B\ne0\) and the formulas for \(Z_j,V\)
give rational coordinates as well. Intersecting the
Gaussian ring with \(\Q\) proves the claim.
\end{proof}

\subsection{A bound for all possible inputs}

For a finite support \(T\) of the permitted primes let
\[
 \mathcal U(T)=\{x\in R_T:x,x-\Delta\in R_T^\times,\
                                  x\equiv1\bmod3R_T\}.
\]
This list is finite and computable by the effective unit
equation bound of Gy\H ory and Yu~\cite[Theorem 1]{GY36},
applied to \(x/\Delta+(1-x/\Delta)=1\) after adjoining
the primes of \(\Delta\). It contains no one, since
\(1-\Delta=-119\) is not a unit. Given any entry \(x\)
of a solution, \(v_5(x-1)\) determines \(k,r,i,j\).
A further bound detects even the possible denominators of
the inputs.

\begin{lemma}\label{lem:height86}
Let \(H(a/d)=\max(|a|,d)\) for a reduced rational with
\(d>0\). For any support \(S\) as in Lemma~\ref{lem:gaussian86}
and a solution in \(R_S\), if \(x_j=A/q\) in lowest
terms with \(q>0\), then
\[
                \prod_{h=1}^r H(t_h)^4
                          \le K_{k,r}|A-q|
\]
with an effective constant. When \(|A-q|\ll N\),
the union of the possible input tuples lies in a list
of size \(O_{k,r}(N^{1/2}(1+\log N)^{r-1})\), with
the implied constant also depending on that in \(\ll\).
\end{lemma}
\begin{proof}
Write \(C_h=a_h/d_h\) in lowest terms with \(d_h>0\).
Each \(a_h^2+d_h^2\) is prime to every prime of \(S\),
since \(-1\) is a nonsquare there. Hence the full product
of these integers divides \(A-q\) in \(\Z\) by the formula
for \(x_j\). This argument preserves multiplicities.
The height of \(1+10t_h\) is at least \(H(t_h)/11\)
by applying the inverse affine map, and multiplication
by \(17\cdot5^{\lambda_h}\) decreases height by at most
this factor after squaring. This proves the first assertion.
For \(2^{u_h}\le H(t_h)<2^{u_h+1}\) there are
\(O(2^{2u_h})\) possibilities. Sum the product of these
bounds over \(\sum u_h\le(\log_2 N)/4+O(1)\), grouping
by the sum.
\end{proof}

In particular the list of all solutions for a finite support,
including their labels and inputs, can be computed. The
possible labels come from the finite list of \(x\)'s,
the input bound is independent of their membership in
the support, and \(V\) is forced. All remaining checks
are rational arithmetic. For a finite list of old entries
there are only finitely many possible tuples even over
future supports, again by the same bound. Whether any
of those tuples is admissible depends on finitely many
primes, found by factoring the denominators of its
inputs and its recovered witnesses. Cases of a zero
factor are discarded before taking reciprocals.

\subsection{Identities among the prime forms}

Fix the input \(\mathbf t\in R_T^r\) of a request.
In independent variables \(z_1,\ldots,z_m\) consider
\begin{equation}\label{eq:forms86}
 z_j,\quad z_j-\Delta,\quad
 L'_h=1+C_h(t_h)\left(\sum_j c_jz_j-1\right).
\end{equation}
These forms are pairwise nonassociate. For \(m=1\)
the extra roots \(1-1/C_h\) have distinct negative
valuations at five.

\begin{lemma}\label{lem:identity86}
Let \(f,g\) be products of integer powers of the forms
in \eqref{eq:forms86} times rational \(T\)-units.
If \(f-g=\Delta\) identically and one of the functions
is nonconstant, then \(f=z_j\) or \(\Delta-z_j\) for some \(j\).
\end{lemma}
\begin{proof}
After clearing the common poles write
\[
                       aP-bQ=\Delta D ,
\]
where the three products are pairwise coprime and
\(a,b\) are \(T\)-units. At each prime divisor a pole
of either function must be a common pole of equal order,
and a zero of one forces order zero in the other.
Let \(d=\max(\deg P,\deg Q,\deg D)\).
Restriction to a general affine line gives a map \(f\)
of degree \(d\) on the projective line. Indeed the
line preserves the degrees, avoids intersections of
distinct hyperplanes and preserves coprimality.
Its fibres over \(0,\Delta,\infty\) are supported on
at most \(2m+r+1\) points including infinity.
Riemann--Hurwitz gives \(d+2\le2m+r+1\).

Use the minimum coefficient valuation at five on the
top homogeneous parts. This valuation adds on products
by reduction after scaling. For each product its value is
\(\sum_h e_h M^h\), where \(e_h\) is the exponent of
\(L'_h\). All other leading forms have valuation zero.
Among terms of degree \(d\) the least valuation must
occur at least twice. The right side has valuation
one modulo \(M\) if it occurs, whereas the two left
terms have valuation zero modulo \(M\).
Thus both left terms have degree \(d\) and their top
valuations coincide. Since \(d<M\), the two exponent
vectors agree. Coprimality gives zero for every entry.

Reduction modulo five now makes \(aP=bQ\).
For each \(j\), the total exponents from \(z_j,z_j-\Delta\)
in \(P,Q\) must agree. When positive, the two powers of
this common exponent occur on opposite sides. Choose
one such \(j\), say with exponent \(v\), and set \(z_j\)
to the endpoint at which \(P\) vanishes. The surviving
factor in \(Q\) has absolute value \(\Delta^v\).
The other factors of \(Q\) are coordinate factors.
For \(m\ge2\), no factor of \(D\) becomes constant or
associate to any of these remaining factors of \(Q\).
For an extra form in two variables this follows since
its remaining root
\((1-1/C_h-c_jz_j)/c_l\), \(l\ne j\), has negative
valuation at five. In higher dimensions at least two
variables remain in each extra form. Thus unique
factorisation gives \(D=1\) and no other factor in \(Q\).
The identity at the endpoint gives \(v=1\) by valuation
at five. For \(m=1\), \(D\) can contain only extra
forms. Each is a unit at five at the endpoint, so again
\(v=1\). Each is even at two there, since \(C_h\) is odd
and both endpoints are even. Comparison at two forces
\(D=1\). The original identity now fixes both leading
coefficients, giving precisely the claimed alternatives.
\end{proof}

\subsection{Adding just one solution}

\begin{lemma}\label{lem:add86}
Fix a finite support \(T\) and a request
\((k,r,i,\mathbf t)\) with \(\mathbf t\in R_T^r\).
One can effectively adjoin \(1+2m+r\) distinct permitted
primes above any given bound. The entire list of solutions
of \eqref{eq:unit86}, for all labels and all inputs in
the enlarged ring, gains exactly one tuple, for the given
request. Its vector of \(x_j\)'s can avoid any specified
finite list of proper rational algebraic subsets of
\(\mathbb A^m\).
\end{lemma}
\begin{proof}
Write \(C_h(t_h)=a_h/d_h\) as before. Each \(d_h\)
is an odd square supported on \(T\), since \(17\) and
five are outside \(T\). In the \(m+1\) independent
variables \(q,A_1,\ldots,A_m\) require the forms
\begin{equation}\label{eq:primes86}
 q,\qquad A_j,\quad A_j-\Delta q,\qquad
 P_h=d_hq+a_h\left(\sum_jc_j A_j-q\right)
\end{equation}
to be positive primes three modulo four. We intend
\(z_j=A_j/q\). To obtain the required coordinates impose
\begin{equation}\label{eq:crt86}
 z_j\equiv1+3B(\mathbf t)5^{L_j}
                  \pmod {3B(\mathbf t)5^{L_j+1}}
\end{equation}
at the primes outside \(T\) dividing this modulus,
interpreting the congruence in their local integer rings.
The denominator \(q\) is a unit there.

\emph{Local conditions on the primes.}
At every prime in \eqref{eq:crt86} we prescribe
\(A_j/q\equiv1\) modulo that prime. Hence \(P_h/q\)
is a unit and so is \((A_j-\Delta q)/q\), since neither
seven nor seventeen divides \(B\). Indeed \(119=7\cdot17\),
\(-1\) is a nonsquare at seven and all \(C_h\) are zero
modulo seventeen. At two prescribe \(q\equiv A_j\equiv3\bmod4\),
compatible with the higher powers in \eqref{eq:crt86}.
All the forms are three modulo four since the \(d_h\)
are odd squares.

Outside the prescribed primes, if \(p\ne7,17\) and
\(p\nmid\prod d_h\), take \(q=A_j=1\) modulo \(p\).
At seventeen take \(q=1,\ A_j=2\), since
\(\Delta\equiv1\bmod17\) and \(17\mid a_h\).
At seven or a prime of a denominator take
\(q=1,\ A_j=1+u\) for every \(j\). Choose \(u\ne0\)
with \(-17u\) a nonsquare and avoid \(-1,\Delta-1\).
There are at least three choices before the exclusions.
If \(p\mid d_h\), then \(P_h=a_hu\bmod p\) is nonzero.
Otherwise \(C_h\) reduces to seventeen times a square,
possibly zero, since \(\lambda_h\) is even. Thus
\(P_h/d_h=1+C_hu\bmod p\) is again nonzero.

\emph{Prime count.}
All forms are pairwise nonproportional by
\eqref{eq:forms86}. There is a real box with positive
volume on which all forms are positive, obtained near
\(q=1,\ A_j=121\) for all \(j\).
Dilate a fixed such box by \(N\), imposing the fixed
progressions by Chinese remaindering. The prime linear
forms theorem~\cite[Theorem 1.6]{TT36} gives
\(\gg N^{m+1}/(\log N)^{1+2m+r}\) tuples of primes.
Indeed the local factors are positive by the preceding
checks and are \(1+O(p^{-2})\) away from a finite set
by pairwise independence. Prime powers of exponent at
least two cost \(O(N^{m+1/2}(\log N)^{O(1)})\) in
the weighted sum by fixing the value of one form.
Coinciding primes and the finitely many prescribed
proper algebraic subsets cost \(O(N^m)\) tuples.
Here a nonzero polynomial of degree \(d\) in the box
has \(O(dN^m)\) zeros by the polynomial grid bound.
The map to \(\mathbf z\) is dominant.

\emph{The new entries.}
Write \(T'\) for the enlarged support. With \(T,m,r\)
fixed, the equation \(x/\Delta+(1-x/\Delta)=1\)
has bounded support size and primes \(O(N)\).
Lemma~\ref{lem:rad36} bounds all exponents by \(N^{o(1)}\).
Substitute the prime forms for the new primes in a
possible equation \(f-g=\Delta\) for \(x,x-\Delta\).
There are \(N^{o(1)}\) signed exponent choices. Each
nonidentity costs \(O(N^{m+o(1)})\) tuples after
clearing denominators. In an identity both functions
have scaling degree zero by replacing all variables
by their multiples by an indeterminate. In terms of
\(z_j=A_j/q\) the new forms divided by \(q\) are
precisely \eqref{eq:forms86}, up to \(T\)-units.
Constants use none of the new prime forms by unique
factorisation. Lemma~\ref{lem:identity86} and reduction
modulo three leave exactly
\[
              \mathcal U(T')=\mathcal U(T)
                      \sqcup\{A_1/q,\ldots,A_m/q\}.
\]
Indeed \(\Delta-z_j\equiv-1\bmod3\), and the new
denominator \(q\) keeps each \(z_j\) off the old list.

\emph{Other inputs and mixed tuples.}
For large \(N\) no new solution using only old entries
can occur, by the finite denominator test after
Lemma~\ref{lem:height86}. If a solution uses any new
entry, its valuation at five after subtracting one
fixes the label and the position. Thus it has the same
\(k,r,i\) as the request. In a nonempty subset \(J\)
of the positions use \(A_j/q\), and in the remainder
use old entries \(\xi_j\), of which there are finitely
many choices. For the possible new input \(\mathbf t'\)
there are \(O(N^{1/2}(1+\log N)^{r-1})\) choices by
Lemma~\ref{lem:height86}, uniformly over the box.
The list can be taken independently of the primes being
tried, by imposing just the product height bound.

For each \(h\) the value
\[
        1+C_h(t'_h)\left(
        \sum_{j\in J} c_j A_j/q+
                      \sum_{j\notin J}c_j\xi_j-1\right)
\]
must be a \(T'\)-unit. Its numerator and denominator
have size \(N^{O(1)}\), since its input has polynomially
bounded height. There are only \((1+\log N)^{O(1)}\)
signed exponent patterns on the fixed number of prime
positions. Substituting the forms again, every
nonidentity has degree \(O(1+\log N)\) after clearing.
All these exclusions together therefore cost at most
\(N^{m+1/2+o(1)}\) tuples.

An identity requires the numerator linear form to be
proportional to one of \eqref{eq:primes86}.
Its nonempty set of \(A_j\) coefficients rules out \(q\).
In the singleton case its root in the active coordinate,
\[
        \frac{1-1/C_h(t'_h)-\sum_{j\notin J}c_j\xi_j}{c_l}
                   \qquad(J=\{l\}),
\]
has valuation \(-\lambda_h\) at five, ruling out
both coordinate factors. Here only candidates with
\(t'_h\) integral at five need be tested.
Consequently \(J\) is the entire set and the form
is proportional to some \(P_{h'}\). Setting every
\(A_j=q\) fixes the scalar, so
\(C_h(t'_h)=C_{h'}(t_{h'})\). The valuations force
\(h=h'\), and injectivity gives \(t'_h=t_h\).
This holds for every \(h\). Conversely the prescribed
tuple works by \eqref{eq:crt86} and \(Y_h=P_h/(d_h q)\).

The total exclusions are smaller than the prime count.
To find a tuple, search the boxes and compare the complete
finite solution lists, also testing the requested avoidance.
These are effective tests. The argument for termination
requires no effective rate in the prime count.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:unit86}]
Begin with the empty support, where the two rational
units \(1,-1\) cannot differ by \(120\). Dovetail the
programs on all rational tuples and enumerate all requests
\((k,r,i,\mathbf t,u)\) with \(u\in W_i(\mathbf t)\),
once each. At each stage process the earliest outstanding
enumerated request whose tuple belongs to the current
ring, if one exists. Apply Lemma~\ref{lem:add86} once
for it, using primes above the stage number and all
earlier primes. If the resulting support size will be
\(l\), also require primes greater than \(2^{l^2}\) and
large enough that \(b\) there is at least \(l\).
At stage \(s\) require the new point to avoid the zeros
of the first \(s\) nonzero integer polynomials in the
\(m\) coordinates \(x_j\) in a fixed enumeration for that
dimension.

The final support is recursive by the stage bound and
has the stated sparsity. Every rational tuple belonging
to the final ring belongs to a finite stage. Each eligible
request is eventually processed, since it has just finitely
many predecessors. Conversely every solution over the
union occurs at a finite stage, by its finitely many
denominators. The exact increment in Lemma~\ref{lem:add86}
gives the count. For a fixed input, a proper closed subset
of the graph projects into a proper closed subset of
affine space after taking closure. Over \(\overline{\Q}\)
one may take a product of conjugates to obtain a nonzero
rational polynomial vanishing there. Only finitely many
points meet it. This proves the density assertion, and
Lemma~\ref{lem:gaussian86} gives all intermediate rings.
\end{proof}

\subsection{A finite list of imaginary quadratic fields}

\begin{corollary}\label{cor:im86}
Given a finite list of imaginary quadratic fields, one
choice of the support and polynomials in
Theorem~\ref{th:unit86} works for every listed \(K\)
and every
\[
                 R\subseteq D\subseteq\mathcal O_K[S^{-1}].
\]
All the primes in \(S\) are inert in every listed field.
The input sets are still the subsets of rational tuples.
The two-witness lower bound holds over each fixed \(D\).
\end{corollary}
\begin{proof}
Let \(\Delta\) now be the least common multiple of \(120\)
and the absolute discriminants, so \(v_5(\Delta)=1\)
by the quadratic discriminant formula. Replace the factor
\(17\) in \(C_h\) by \(\Delta-1\) and replace \(3\)
in the definition of \(x_j\) and in \eqref{eq:crt86}
by \(\Delta\). Require primes greater than \(\Delta\)
and congruent to \(-1\) modulo \(\Delta\). The quadratic
character of each field is odd and has conductor dividing
\(\Delta\), giving inertness.

In the proof of Lemma~\ref{lem:gaussian86} an inverted
prime is again a prime element. Thus every unit is
a rational unit times an ordinary unit \(\zeta\) in
\(\mathcal O_K\). A unit congruent to one modulo three
is rational, since dividing by its conjugate yields
\(\zeta^2\equiv1\bmod3\). Indeed a nonzero
\(\zeta^2-1\) has absolute norm at most four, whereas
divisibility by three would force norm at least nine.
The argument at five uses \(L_j+1\) in place of \(L_j\).
If \(1+10t_h\) is purely imaginary then
\(\operatorname{Tr}_{K/\Q}(t_h)=-1/5\notin R\), impossible.
Thus the same descent holds. For the lower bound choose
an integral basis \(1,\omega\) for the quadratic ring.
Then \(D=R+I\omega\) with \(I\) an ideal in \(R\).
This ideal is principal, so membership in each fixed
\(D\) is decidable. Factoring over \(K\) again decides
the one-witness question.

For the construction, the height bound is unchanged up
to a constant. The top valuations and the comparison at
the endpoint in Lemma~\ref{lem:identity86} are unchanged,
since \(v_5(\Delta)=1\). At two each extra factor at an
endpoint is even as before.
For the prime forms, take \(q,A_j\equiv-1\bmod\Delta\),
compatible with the new congruences. Since \(d_h\) is a
square on the old support it is one modulo \(\Delta\),
so \(P_h\equiv-1\bmod\Delta\). Every prime of
\(\Delta-1\) makes all \(C_h\) zero and \(B\) one
modulo that prime. Use \(q=1,\ A_j=2\) there.
At an old denominator prime choose \(u\ne0\) with
\(-(\Delta-1)u\) nonsquare, avoiding \(-1,\Delta-1\)
as before. At all other unprescribed primes use \(q=A_j=1\).
Use the box near \(q=1,\ A_j=\Delta+1\). Neither the
subsequent exclusions nor the enumeration require any
further change.
\end{proof}

\subsection{What can be retained over the ordinary integers?}

\begin{corollary}\label{cor:prime86}
For the same recursive \(S\) as in Theorem~\ref{th:unit86},
fix \(k,r,i\). There are \(2k-1+r\) homogeneous linear
forms in \(k\) ordinary integers, with coefficients polynomial
in the integer inputs \(\mathbf t\), such that
\[
 \#\{\mathbf v\in\Z^k:\text{all form values are distinct
                      primes of }S\}
                          =\#W_i(\mathbf t).
\]
The same point set results from requiring just that the first
coordinate be positive and the product be a nonzero squarefree
integer up to sign supported on \(S\). In particular at \(r=1\)
there are six forms in three variables or eight forms in four.
If only existence is wanted, omit the sign and squarefreeness
and test the product for being nonzero with all prime divisors in
\(S\).
\end{corollary}
\begin{proof}
Use \(q,U_1,\ldots,U_m\) as the ordinary integers. Put
\[
 A_j=q+3B(\mathbf t)5^{L_j}(q+5U_j),\qquad
 P_h=q+C_h(t_h)\left(\sum_jc_jA_j-q\right).
\]
Take \(q,A_j,A_j-\Delta q,P_h\).
For any nonzero product supported on \(S\), division by
\(q\) recovers an \(R\)-point with \(Z_j=U_j/q\).
Every point over \(R\) entered by one application of
Lemma~\ref{lem:add86}. At its entry all \(d_h=1\)
since the input is integral. The congruence
\eqref{eq:crt86} gives integral \(U_j\) since the
integer modulus has no prime factor in the support.
The form values are then distinct positive primes
and the common denominator of the \(x_j\)'s in lowest
terms is this prime \(q\). Any integral lift must
multiply the vector by a nonzero integer, since the
denominator already divides its first coordinate.
Squarefreeness and positivity of the first coordinate
select exactly the original vector.
\end{proof}

Thus the product test is a fixed recursive predicate.
Removing it is a different problem. In particular the
construction over the localisation produces no points
of \eqref{eq:unit86} with all witnesses in \(\Z\) at
integer inputs, because two integer units cannot differ
by \(120\).

\begin{example}\label{ex:prime86}
Take \(k=2,\ r=1,\ L_1=1,\ t_1=0\) as a local example.
Then \(C=17\cdot5^{10}\), \(B=1+C^2\).
For \(q=127,\ U_1=507\) one has \(q+5U_1=2662\).
The three other prime values are
\[
\begin{aligned}
 A&=1100518226623535196307,\\
 A-120q&=1100518226623535181067,\\
 q+C(A-q)&=182703221216797835303320312627 .
\end{aligned}
\]
The script \path{verification86/unit86.py} verifies
primality by recursive order certificates. These primes
illustrate the local conditions. We make no assertion
that this particular block passes the full finite unit
equation test or is selected by the construction.
\end{example}

\subsection{Detecting rationality by three translates at each scale}
\label{sec:rational86}

A set of inverted primes can be infinite in the next lemma.
A prime having only one extension contributes no rank to
the group of quotients of a unit by its conjugate. We use
this fact before applying a quantitative unit equation.

\begin{lemma}\label{lem:rational86}
Let \(K\) be a number field of degree at most \(d\).
Let \(S\) be any set of rational primes, all but at most
\(b\) of which have exactly one place in \(K\).
Put \(A=\mathcal O_K[S^{-1}]\) and
\[
    R=(b+1)(d-1),\qquad
    N=3^{30^{15}(3R+1)}+186.
\]
For every \(x\in K\setminus\Q\) there are at most \(N\)
distinct nonzero rational numbers \(m\) for which
\[
                    x-m,\quad x-2m,\quad x-4m
                             \quad\text{all belong to }A^\times.
\]
The bound is independent of \(K,S,x\). No residue condition
on \(x\) is required. The same implication applies to unit
tests in any unital subring of \(A\) when the displayed
differences belong to that subring.
\end{lemma}

\begin{proof}
Choose an embedding \(\sigma:K\longrightarrow\overline\Q\)
such that \(y=\sigma x\ne x\). Let \(S_0\subseteq S\)
consist of the primes with more than one place in \(K\).
The image
\[
      \Gamma=\{u/\sigma u:u\in A^\times\}
                   \subseteq\overline\Q^\times
\]
has rank at most \(R\). Indeed, writing \(h=[K:\Q]\),
the element \(u^h/\operatorname{Norm}_{K/\Q}(u)\) is a unit
outside \(S_0\). At the sole place over \(p\in S\setminus S_0\)
this follows from \(e_p f_p=h\), and it is immediate away
from \(S\). Thus \(\{g^h:g\in\Gamma\}\) is contained in the image of
the \(S_0\)-unit group under the same homomorphism. Its
kernel there contains the rational \(S_0\)-units of rank
\(|S_0|\). The unit theorem gives the asserted bound
\(h-1+(h-1)|S_0|\le R\), including for infinite \(S\).

Write \((a_1,a_2,a_3)=(1,2,4)\),
\((c_1,c_2,c_3)=(-2,3,-1)\), and put
\[
           u_i(m)=\frac{x-a_i m}{y-a_i m}.
\]
All denominators and numerators are nonzero for rational
\(m\), and none of the three functions takes the value one
there. Since \(\sum_i c_i=\sum_i c_i a_i=0\), we have
\[
    \sum_i\frac{c_i}{u_i-1}
            =\sum_i\frac{c_i(y-a_i m)}{x-y}=0 .
\]
Clearing the three factors gives a sum of six terms
\begin{equation}\label{eq:rational86}
                \sum_{i=1}^3 c_i (u_i+u_j u_k)=0,
                  \qquad \{j,k\}=\{1,2,3\}\setminus\{i\}.
\end{equation}

No nonempty proper subsum vanishes identically in \(m\).
In fact at infinity all \(u_i\) have value one. A vanishing
subsum would therefore use each coefficient once, since
\(-2r_1+3r_2-r_3=0\) with \(0\le r_i\le2\) integral
requires \(r_1=r_2=r_3\).
The all-linear choice is impossible because
\[
        \sum_i c_i u_i=(x-y)\sum_i\frac{c_i}{y-a_i m}
            =\frac{-6(x-y)m^2}{\prod_i(y-a_i m)} .
\]
A choice with two linear terms, say
\(c_i u_i+c_j u_j+c_k u_i u_j\), after division by
\(u_i u_j\) and removal of the nonzero factor \(y-x\),
would give
\[
                \frac{c_i}{x-a_j m}+\frac{c_j}{x-a_i m}=0 .
\]
The numerator has nonzero constant term \(-c_k x\).
The other choices follow by taking complements in
\eqref{eq:rational86}. Each of the \(2^6-2\) proper nonempty
subsums has numerator of degree at most three after
multiplication by \(\prod_i(y-a_i m)\). At most \(186\)
scales can therefore give any such vanishing.

For a remaining scale satisfying the unit tests, all three
\(u_i\) lie in \(\Gamma\). Divide \eqref{eq:rational86}
by \(-c_2u_2\), moving that term to the right.
The five monomial ratios lie in the image of \(\Gamma^3\)
under a fixed monomial homomorphism into
\((\overline\Q^\times)^5\), hence in a group of rank at
most \(3R\). Here \(\Gamma^3\) denotes the direct product.
The coefficients are fixed and the solution is nondegenerate.
Theorem~1.1 of J.-H. Evertse, H.~P. Schlickewei and
W.~M. Schmidt,
\href{https://arxiv.org/pdf/math/0409604\#page=2}{Linear
equations in variables which lie in a multiplicative group},
\emph{Annals of Mathematics} \textbf{155} (2002), 807--836,
bounds their number by \(\exp(30^{15}(3R+1))\).
One of the five ratios is \(u_1u_2/u_2=u_1\).
As \(x\ne y\), this is injective in \(m\). The integer
bound in the statement follows from \(\exp(1)<3\).
\end{proof}

For example, for a nonzero integer \(M\) it suffices to
require the \(N+3\) elements
\[
                     x-2^j M\qquad(0\le j\le N+2)
\]
to be units. These include the triples for the \(N+1\)
scales \(2^j M\), \(0\le j\le N\). One equation asserting
that their product has an inverse enforces rationality.
This is a necessary condition on solutions of the unit
tests. It does not assert that every rational input passes
them.

\section[Algebraic inputs with few witnesses]{Counting on localised number rings at arbitrary inputs}
\label{sec:fields87}

The earlier construction~\cite[Theorem 266.2]{Full56} uses ordinary integer inputs in every
number field admitting an inert prime. We now allow arbitrary
ring inputs. A rational tuple is recognised inside the larger
ring with the same two witnesses that record a computation.
An algebraic argument then costs one fewer witness than the
degree of the field. We first state the result on rational
tuples, with the rejection of all other tuples included in
the assertion.

\begin{theorem}\label{th:fields87}
Let \(K\) be a number field admitting an inert rational prime,
and put \(d=[K:\Q]\). Given a computable nondecreasing
unbounded function \(b\) on \(\mathbb N\), one can construct a
recursive set \(S\) of inert primes with
\[
    \#(S\cap[1,x])\le b(x),\qquad
    \sum_{p\in S}p^{-\epsilon}<\infty\quad(\epsilon>0).
\]
Write \(R=\Z[S^{-1}]\), \(A=\mathcal O_K[S^{-1}]\).
For all \(k\ge2,r\ge1,i\ge0\) there is an explicit integer
polynomial in \(r\) arguments and \(k\) witnesses such that
for every \(R\subseteq D'\subseteq A\) and every
\(\mathbf t\in(D')^r\) its number of witness tuples over
\(D'\) is
\[
       \begin{cases}
         \# W_i(\mathbf t)&\mathbf t\in R^r,\\
         0&\text{otherwise}.
       \end{cases}
\]
Here the programs are those of Theorem~\ref{th:unit86}.
Every witness of every solution belongs to \(R\).
At rational inputs in the ring the hypersurface is smooth,
geometrically integral and rational. It contains no nonconstant
image of the affine line, and every infinite subset of its
ring points is Zariski dense. The polynomials are independent
of \(b\).
\end{theorem}

In particular every computably enumerable subset of \(R^r\),
including \(\Z^r\), has a two-witness definition with at most
one witness tuple, simultaneously in all these rings.
The count two is optimal for a computably enumerable complete
subset of \(\mathbb N\) under integer inputs. Indeed \(D'\)
is a submodule of a finite free module over the principal
ideal domain \(R\). For each fixed \(D'\) a finite generating
list and elementary divisors give a decision procedure for
membership, using the recursive support. Factorisation over
\(K\) then decides any one-witness question. This lower bound
does not require a uniform method of finding generators
from a description of an arbitrary subring.

\subsection{Two lists of translates}

Let \(n_0\) be the bound of Lemma~\ref{lem:rational86}
for \(d\) and zero exceptional primes. Use the normal closure
and the conjugacy class of a full cycle as in
\cite[Section 265]{Full56}. Let \(f\) be a conductor for the
maximal abelian subextension and fix a compatible unit class
modulo \(f\). Choose distinct odd primes \(l,\beta,q\)
outside \(2f\), with \(l>n_0+6\) and \(q>2^{n_0+5}\).
Require also that \(l\) avoid the discriminant of a fixed
integral primitive generator \(\theta\) of \(K\). Take
\(\Delta\) to be the least common multiple of \(8,f,l,\beta,q\)
and all primes at most \(n_0+6\). Choose a unit class
\(\rho\bmod\Delta\) extending the class modulo \(f\) with
\[
               \rho\equiv1\bmod l,\qquad
               \left(\frac{-\beta}{p}\right)=-1
                  \quad(p\equiv\rho\bmod\Delta).
\]
The latter condition can be imposed at \(\beta\) after choosing
the class at eight, by reciprocity. Each selected prime will
have this class and the specified Frobenius. Set
\[
 \mathcal A=\{0\}\cup\{-\Delta 2^j:0\le j\le n_0+3\},
 \qquad
 \mathcal B=\mathcal A\setminus\{-\Delta 2^{n_0+3}\},
 \qquad C_0=\prod_{a\in\mathcal A}(1-a)^2 .
\]
All differences of distinct members of \(\mathcal A\)
have order one at \(q\). Only use primes larger than
\(10l+10\max_{a\in\mathcal A}(1-a)+\Delta\).
In particular every \(1-a\) is prime to the support.

For \(m=k-1\) keep the weights \(c_j\) of
Section~\ref{sec:unit86}, each nonzero, of sum one and
of absolute value at most two. Keep also the distinct positive
labels \(L_j=L(k,r,i,j)\) with computable inverse.
Use \(D=2l\varphi(\Delta)\) and a positive multiple \(M\)
of \(D\) greater than \(m|\mathcal A|+r|\mathcal B|+1\).
Put
\[
 \begin{aligned}
 C_h&=C_0 q^{M^h}(1+2q t_h)^D,\\
 H&=\prod_{h=1}^r(1+\beta C_h^2),\\
 x_j&=1+\Delta H q^{L_j}(1+q Z_j),\\
 w&=\sum_j c_jx_j,\qquad
 Y_{h,a}=1+\frac{C_h}{1-a}(w-1)\quad(a\in\mathcal B).
 \end{aligned}
\]
Our polynomial in witnesses \(Z_1,\ldots,Z_m,V\) is
\begin{equation}\label{eq:fields87}
    V U-1,\qquad
    U=\prod_{j=1}^m\prod_{a\in\mathcal A}(x_j-a)
                \prod_{h=1}^r\prod_{a\in\mathcal B}Y_{h,a}.
\end{equation}
All coefficients are integers by the choice of \(C_0\).

On a solution in \(A\) the unit tests force each \(x_j\)
to be rational by Lemma~\ref{lem:rational86}, using the
scales \(-\Delta 2^j\), \(0\le j\le n_0\).
The same holds for \(Y_{h,0}\). Indeed
\(Y_{h,0}-a=(1-a)Y_{h,a}\). The proof of that lemma uses
only that the quotient of a translate by its conjugate
lies in the group \(\Gamma\) there. The rational factor
\(1-a\) cancels in each such quotient.
At every place above \(q\) the product \(H\) is one modulo
\(q\), and \((w-1)/(\Delta q^{\min L_j})\) reduces to the
weight of the unique least label. Hence \(w\ne1\).
Consequently \(C_h\in\Q\), and every conjugate of
\(1+2qt_h\) differs from it by a root of unity as a ratio.
This ratio is one modulo \(q\) in the ring of integers
of a normal closure localised at \(S\). Its difference
from one is integral and bounded by two at every
archimedean place. The norm gives equality since \(q>2\).
Thus \(t_h\in R\). Now \(H>0\), and solving the formulas
gives \(Z_j,V\in R\). Conversely rational solutions persist
in every indicated ring.

At rational inputs \(v_q(C_h)=M^h\), and the value determines
\(t_h\) since opposite rational \(D\)-th roots cannot both
be one modulo \(q\). For fixed inputs the \(x_j\) are invertible
affine changes of coordinates and \eqref{eq:fields87} gives
a graph over a hyperplane complement. Polynomial maps from
the affine line make every \(x_j\) constant. This gives
the geometric statements except for density.

\subsection{An identity among all the translates}

In independent variables \(z_1,\ldots,z_m\) use the forms
\[
 z_j-a\quad(a\in\mathcal A),\qquad
 L_{h,b}=1+\frac{C_h}{1-b}\left(\sum_jc_j z_j-1\right)
                                     \quad(b\in\mathcal B)
\]
at a fixed rational input over a finite old support \(T\).
These are pairwise nonassociate. For the second list compare
values at the all-ones tuple, then slopes, whose orders at
\(q\) distinguish \(h\). If \(m=1\), their roots have
negative order at \(q\), unlike the coordinate roots.

\begin{lemma}\label{lem:identities87}
If every \(u-a\) for \(a\in\mathcal A\) is a product of
integer powers of these forms times a rational \(T\)-unit,
then \(u\) is constant or \(u=z_j\) for some \(j\).
\end{lemma}
\begin{proof}
In the nonconstant case clear the common poles with a
product \(Q\) of the forms and put \(P_a=Q(u-a)\).
The polynomials \(Q,P_a\) are pairwise coprime since at
a pole all translates have the same order and at a zero
the other translates are nonzero. Their scalar factors
are \(T\)-units. Write \(d_0=\max(\deg Q,\deg P_a)\),
taking the maximum over all \(a\). On a general affine
line the rational function has degree \(d_0\), since the
line preserves degrees and avoids intersections of distinct
hyperplanes. The three fibres over any two different
shifts and infinity have at most
\(m|\mathcal A|+r|\mathcal B|+1\) points in their union.
Riemann--Hurwitz gives \(d_0<M\).

For distinct \(a,b\) compare the degree \(d_0\) parts in
\[
                         P_a-P_b=(b-a)Q .
\]
At least two terms have degree \(d_0\), since the identity
expresses every other \(P_c\) in terms of the same pair.
The minimum coefficient order at \(q\) of the leading part
of each product is \(\sum_h e_h M^h\), where \(e_h\) counts
all its factors from the \(h\)-th list with multiplicities.
This follows by multiplicativity of the Gauss valuation.
The right side has order one modulo \(M\) when present,
whereas each left term has order zero modulo \(M\).
The minimum must occur twice, hence both left terms have
degree \(d_0\) and the same order. Uniqueness of the base
\(M\) expansion gives the same counts in every \(P_a\).
Since \(|\mathcal A|>|\mathcal B|\) and the \(P_a\) are
coprime, these counts vanish.

Modulo \(q\) the \(P_a\) coincide. Each is a nonzero scalar
times a monomial there, so the total exponent of each
coordinate is the same for all of them. Fix a coordinate
\(j\) with positive exponent \(v\). Pairwise coprimality
shows that for a permutation \(\pi\) of \(\mathcal A\),
\(P_a\) contains exactly \((z_j-\pi(a))^v\) in this coordinate,
and \(Q\) contains no such factor.
At \(z_j=\pi(a)\) compare \(P_b\) with \((a-b)Q\).
When \(m\ge2\), no factor of \(Q\) becomes constant or
associate to a surviving factor of \(P_b\). In two variables
a remaining extra form has its root of negative order at
\(q\), and with more variables it still involves at least
two coordinates. Thus \(Q=1\) and there are no other
coordinates in \(P_b\). Comparing orders at \(q\) gives
\(v=1\).

If \(m=1\), each factor of \(Q\) is an extra form and is
a unit at \(q\) at the endpoint, again giving \(v=1\).
Each extra form there is even at two because \(C_h\)
and \(1-b\) are odd and the endpoint is even.
If \(Q\ne1\) we would have
\[
   v_2(\pi(a)-\pi(b))>v_2(a-b)
                         \quad(a\ne b)
\]
since the scalar factors are units at two. Summing over
pairs contradicts permutation invariance.
Thus \(u\) is an affine bijection on \(\mathcal A\).
Its only possible nonidentity action is a reflection,
excluded by the different gaps at the two ends.
\end{proof}

\subsection{Choosing one new tuple}

For a finite permitted support \(T\) list all rational \(x\)
such that \(x-a\) is a \(T\)-unit for every \(a\in\mathcal A\).
This list is finite and effective by applying
\cite[Theorem~1]{GY36} to the two shifts \(0,-\Delta\)
after adjoining the prime factors of \(\Delta\).
The value one is excluded since \(1+\Delta\) is not a unit.
In any solution \(v_q(x_j-1)=1+L_j\) specifies the label
and position.

Use the rational height \(H_0(a/d)=\max(|a|,d)\) in lowest
terms with \(d>0\). For every solution over any permitted
support and every \(x_j=A_j/Q_0\) in lowest terms one has
\begin{equation}\label{eq:height87}
      \prod_h H_0(t_h)^{2D}\le C_{k,r}|A_j-Q_0|
\end{equation}
with effective constants for the fixed construction.
Indeed write \(C_h=a_h/d_h\) in lowest terms.
The integer \(d_h^2+\beta a_h^2\) has no prime factor of
the support, by the prescribed nonsquare condition.
The product of these integers divides \(A_j-Q_0\) by
the expression for \(x_j-1\). Each dominates
\(H_0(C_h)^2\), and
\[
 H_0(C_h)\ge
 \frac{H_0(t_h)^D}{(2q+1)^D C_0 q^{M^h}} .
\]
Thus a finite list of possible entries gives a finite
computable list of possible solutions even when future
supports are allowed. For each candidate, recover the
witnesses by the formulas and test the finite set of
denominators. As in Lemma~\ref{lem:height86}, the bound
\(|A_j-Q_0|=O(X)\) gives a list of
\(O(X^{1/D}(1+\log X)^{r-1})\) input tuples by grouping
the heights in dyadic intervals.

Fix a request \((k,r,i,\mathbf t)\) over \(R_T\).
Use \(m+1\) variables \(Q_0,A_1,\ldots,A_m\).
For \(a\in\mathcal B\) write
\(C_h/(1-a)=a_{h,a}/d_h\) with the same denominator as
\(C_h\). Indeed \(C_0\) absorbs \(1-a\), and the denominators
of the arguments are prime to \(2qC_0\). In particular
\(d_h\) is a \(D\)-th power prime to \(\Delta\).
We seek simultaneous distinct positive primes on the forms
\begin{equation}\label{eq:forms87}
 Q_0,\qquad A_j-aQ_0\quad(a\in\mathcal A),\qquad
 d_h Q_0+a_{h,a}\bigg(\sum_j c_j A_j-Q_0\bigg)
                                    \quad(a\in\mathcal B).
\end{equation}
Use the Frobenius condition and residue class specified above.
Set \(z_j=A_j/Q_0\) and, away from \(T\), require
\begin{equation}\label{eq:residues87}
 z_j\equiv1+\Delta H q^{L_j}\pmod{\Delta H q^{L_j+1}}.
\end{equation}
The rational moduli have integral orders away from \(T\).

\paragraph{Local checks.}
Take \(Q_0\equiv\rho\bmod\Delta\) and a unit at the other
primes prescribed by \eqref{eq:residues87}. The congruences
give \(A_j\equiv Q_0\bmod\Delta\). Every form is then
\(\rho\bmod\Delta\) since \(d_h\equiv1\bmod\Delta\).
At any additional prescribed prime the ratios \(z_j\)
are one modulo that prime. Such a prime cannot divide
\(1-a\) for any shift, since then \(H\) would be one
modulo that prime. Thus all forms are local units.

At any unprescribed prime not dividing any \(d_h\) or
any \(1-a\), take \(Q_0=A_j=1\). At a prime dividing some
\(1-a\), all \(a_{h,b}\) vanish modulo this prime by the
squared factors of \(C_0\). Take \(Q_0=1\) and the \(A_j\)
equal to any residue outside \(\mathcal A\), possible since
the prime exceeds \(|\mathcal A|\). At a prime \(p\mid\prod_h d_h\)
take \(Q_0=1\) and \(A_j=1+v\). Use nonzero \(v\) outside
the cosets
\[
           -\frac{1-a}{C_0}(\mathbb F_p^\times)^l
                                   \quad(a\in\mathcal B)
\]
and avoid \(a-1\) for \(a\in\mathcal A\).
Here \(p\) is an inverted prime, so \(p\nmid C_0q\).
There are \(l>|\mathcal B|\) cosets since \(p\equiv1\bmod l\).
Each has \((p-1)/l>|\mathcal A|\) elements by the prime
cutoff and \(\Delta\ge l\). If \(p\mid d_h\), the corresponding extra
form reduces to \(a_{h,a}v\ne0\). Otherwise \(C_h\)
reduces to zero or to \(C_0\) times an \(l\)-th power,
giving nonvanishing again.

\paragraph{Counting and exclusions.}
Use a small real box about \(Q_0=1,A_j=2\) for all \(j\),
where every form is positive since the weights sum to one.
On dilating by \(X\), with the prescribed progressions,
the number of prime tuples is
\[
                 \gg X^{m+1}/(\log X)^{1+m|\mathcal A|+r|\mathcal B|}.
\]
Indeed apply Frei and Tinkov\'a~\cite[Theorem 1.4 and (1.15)]{FT50}
as in \cite[Section 265]{Full56}. The forms are pairwise
nonproportional by the checks before Lemma~\ref{lem:identities87}
and homogenisation. They have finite complexity and the local
factors are positive by the prescribed class at the abelian
conductor and the local checks elsewhere. The product converges
to a positive number by pairwise independence outside finitely
many primes. As in that section, proper prime powers cost
\(O(X^{m+1/2}(\log X)^{O(1)})\) in the weighted sum.
Coincidences and any fixed finite list of proper rational
algebraic subsets to avoid in \(\mathbf z\) cost \(O(X^m)\)
points by the polynomial grid bound and dominance.

Adjoin the displayed primes to form \(T'\).
For a possible entry \(u\) in the enlarged list, the equation
between its shifts at zero and at \(-\Delta\), divided by
\(\Delta\), has bounded support size with primes \(O(X)\).
The same holds pairing zero with each other shift.
As in Section~\ref{sec:unit86}, Lemma~\ref{lem:rad36}
bounds the absolute exponents by \(X^{o(1)}\) for every
shift. Substituting the prime forms for the new primes
in the signed unit expressions therefore leaves only
\(X^{o(1)}\) choices. A nonidentity in any of the shift
relations excludes at most \(X^{m+o(1)}\) points after
clearing denominators. In an identity all expressions
have homogeneous degree zero, by common rescaling and
the nonzero fixed differences. Dividing the forms by
\(Q_0\) gives exactly the forms of Lemma~\ref{lem:identities87}
up to \(T\)-units. Constants use no new forms by unique
factorisation. Thus, away from these exceptions, the new
entries are exactly the \(z_j\), all new because of their
prime denominator \(Q_0\).

No new tuple using only old entries can occur for large
\(X\), by the finite denominator test following
\eqref{eq:height87}. If any new entry occurs, its label
fixes \(k,r,i\) and its position. Use the new entries
on a nonempty set \(J\) of positions and old entries
\(\xi_j\) elsewhere. For each candidate new input
\(\mathbf t'\) from \eqref{eq:height87} require the units
\[
      1+\frac{C_h(t'_h)}{1-a}\left(
        \sum_{j\in J} c_j A_j/Q_0+
        \sum_{j\notin J}c_j\xi_j-1\right)
                              \quad(a\in\mathcal B).
\]
Their numerators and denominators have size \(X^{O(1)}\),
so there are only \((1+\log X)^{O(1)}\) possible signed
unit expressions. Each nonidentity after substitution
costs \(O(X^m(1+\log X))\) points. The total cost is
\(X^{m+1/D+o(1)}\), strictly smaller than the prime count.

In an identity the numerator linear form must be proportional
to a new prime form. It involves an active coordinate, and in
the singleton case its root there has order \(-M^h\) at \(q\),
since the old entries are integral at \(q\).
Here we need only candidates integral at \(q\).
Thus it is an extra form, so \(J\) is the full set.
Setting every \(A_j=Q_0\) fixes the normalisation.
Comparison of slopes at \(q\) identifies \(h\). Consequently
for each fixed \(h\) the list \(C_h(t'_h)/(1-a)\) over all
\(a\in\mathcal B\) is contained in the corresponding list
for \(t_h\). The lists have equal cardinality and their
maxima are \(C_h(t'_h)\) and \(C_h(t_h)\), respectively.
Thus the inputs agree. The intended solution exists by
\eqref{eq:residues87} and \eqref{eq:forms87}.

This proves that a block above any prescribed bound can
add exactly one solution, with the requested avoidance.
Search for it by comparing the finite lists of solutions
before and after adjoining the block, testing the primes,
their Frobenius and the avoidance directly. Termination
uses no effective rate in the prime count.

\begin{proof}[Proof of Theorem~\ref{th:fields87}]
Start with empty support. No entry is possible since the
two ordinary integer units cannot differ by \(\Delta>2\).
Use the scheduling of Theorem~\ref{th:unit86} for all
requests \((k,r,i,\mathbf t,u)\) with \(u\in W_i(\mathbf t)\).
At a stage take the first pending request with inputs in
the current ring, if any. Require all new primes above
the stage, all old primes, \(2^{j^2}\) for the new total
support size \(j\), and a cutoff where \(b\) reaches \(j\).
Avoid the first stage-many nonzero integer polynomials in
the \(m\) coordinates of the new point in a fixed enumeration.
These bounds give recursiveness and both sparsity assertions,
by comparison with \(\sum_{j\ge1}2^{-\epsilon j^2}\).
Every eventual input in \(R\) uses only finitely many primes,
so each eligible request is processed after finitely many
predecessors. Every rational solution appears at a finite
stage, proving the count. A proper closed subset of the
graph projects to a set of smaller dimension and is detected
by a nonzero polynomial in the \(x_j\), using a product
of conjugates when necessary. Thus only finitely many points
at a fixed input lie in that subset. The unit argument after
\eqref{eq:fields87} transfers these conclusions to every
indicated ring.
\end{proof}

\subsection{Three, four and five witnesses for algebraic inputs}

Take the support just constructed. In choosing \(l\) we may
avoid the discriminants of integral primitive generators
for any fixed finite list of subfields, in particular for
all subfields of \(K\). Let \(L\subseteq K\) be such a field,
of degree \(a\), and put \(A_L=\mathcal O_L[S^{-1}]\).
We encode its elements by their rational coordinates in
an integral basis \(1,\omega_2,\ldots,\omega_a\). Such a
basis exists since one is primitive in the additive lattice.
A program on algebraic tuples uses these reduced rational
coordinates as its input.

\begin{corollary}\label{cor:algebraic87}
For each \(r\ge1\) and \(k\ge2\), one can represent the
number of distinct outputs of any such program at every
input in \(A_L^r\) as the number of solutions of one polynomial
over \(\mathcal O_L\) in
\[
                         r(a-1)+k
\]
witnesses. In particular every computably enumerable subset
has a definition with \(r(a-1)+2\) witnesses, unique on
affirmative inputs. If the subset is invariant under
\(\operatorname{Aut}(L/\Q)\), an integer polynomial suffices
at the same count, with exactly
\(|\operatorname{Aut}(L/\Q)|\) solutions at each affirmative
input. For a field with trivial automorphism group this
preserves uniqueness for all computably enumerable subsets.
\end{corollary}

\begin{proof}
For each \(t\) in the input tuple introduce \(a-1\) witnesses
\(b_2,\ldots,b_a\). Feed
\[
                 t-\sum_{j=2}^a b_j\omega_j,
                    \quad b_2,\ldots,b_a
\]
as arguments into \eqref{eq:fields87}, using the program
on the expanded tuple. The theorem forces every argument
to belong to \(R\), so the \(b_j\) are precisely the unique
rational coordinates. Conversely these coordinates lie in
\(R\) for each input from \(A_L\). This proves the count.
To obtain uniqueness, print just zero upon recognising
membership.

For integer coefficients take the polynomial with this
substitution and replace \(VU-1\) by
\[
                         (V-\theta_L)U-l ,
\]
where \(\theta_L\) is the chosen primitive generator.
Take the product of the conjugate polynomials over the
\(a\) embeddings of \(L\), fixing all variables.
Its coefficients are rational algebraic integers.
If a factor vanishes over \(A_L\), work in a normal closure
with \(S\) inverted. There \(U\equiv1\bmod l\) on every
branch since all shifts and \(w-1\) are multiples of \(l\)
and the normalised coefficients are integral. Consequently
\(V\) is congruent to the corresponding conjugate of
\(\theta_L\) modulo \(l\). An automorphism of the normal
closure fixing \(L\) fixes \(V\) and would give the same
congruence for the moved root. Distinct roots stay distinct
at all primes over \(l\) by the discriminant choice.
Hence this root belongs to \(L\), so the successful embedding
is an automorphism of \(L\). No two factors vanish at the
same tuple.

On that branch \(U\) divides \(l\) and is one modulo \(l\),
so is a unit in \(A_L\). Replacing the last witness by
\(1/U\) recovers the original test in the conjugate basis.
Conversely an original solution in that basis gives
\(V=\sigma(\theta_L)+l/U\). The conjugate basis reads the
coordinates of \(\sigma^{-1}\mathbf t\) in the original
basis. Invariance therefore gives exactly one solution
per automorphism at affirmative inputs, and none otherwise.
\end{proof}

\begin{example}
Take \(K=\Q(2^{1/12})\). The prime thirteen is inert.
Indeed two has order twelve modulo thirteen. Any root
of \(X^{12}-2\) in a finite extension has order \(144\),
and thirteen has order twelve modulo \(144\), by expanding
\((1+12)^j\). Thus the reduction is irreducible and
separable. One support works for the fields
\[
                  \Q(\sqrt2),\qquad
                  \Q(\sqrt[3]2),\qquad
                  \Q(\sqrt[4]2).
\]
At one free algebraic argument the respective counts
for arbitrary computably enumerable predicates are three,
four and five witnesses. The middle field is real with only
one real embedding, so all its predicates here use ordinary
integer coefficients with uniqueness. In the other two
fields the assertion for arbitrary predicates uses coefficients
in the integer ring. These examples concern localisations
at a constructed infinite set of primes. No assertion about
three or four ordinary integer witnesses follows.
\end{example}

The script \path{verification87/fields87.py} checks
irreducibility modulo thirteen by polynomial gcds.
On shorter lists with \(\Delta=341880\) it also checks
the affine permutations, the dyadic comparison and
\(465\) instances of the local nonvanishing test at
\(55043341\). It does not enumerate the lists at the
quantitative unit-equation bound.

\begin{remark}\label{rem:classes87}
One may also prescribe a reduced class modulo a fixed
integer \(g\), provided it agrees with the chosen Frobenius
on the intersection of the maximal abelian subfield with
\(\Q(\zeta_g)\). Choose the three auxiliary primes outside
\(g\), use the least common multiple with \(g\) in defining
\(\Delta\), and prescribe the common class first.
Indeed the compatibility condition is exactly that for
the two cyclotomic restrictions to extend to one automorphism
of their compositum. Extend this automorphism further to
\(\Q(\zeta_{\operatorname{lcm}(f,g)})\) before the other
local choices. This does not change the argument at any
of the three auxiliary primes. For example in the cubic
field generated by a root of \(X^3-X-1\) we can require
all selected primes to be eleven modulo twelve.
The polynomial is irreducible by the rational root test,
and the discriminant \(-23\) gives normal group \(S_3\)
and maximal abelian subfield \(\Q(\sqrt{-23})\).
This field is disjoint from \(\Q(\zeta_{12})\) by
ramification at twenty-three.
\end{remark}

\section[Pairing and preservation of counts]{Polynomial pairing and preservation of witness counts}
\label{sec:units87}

There are two ways in which the number of variables in
Corollary~\ref{cor:algebraic87} might be too large.
Its bound increases with the number of free arguments.
Also, passage to integer coefficients can multiply the number
of witnesses. We remove the first dependence by a polynomial
injection and the second multiplicity by keeping track of the
field generated by a point.

\begin{theorem}\label{th:compress87}
Let \(K\) have degree \(d\) over \(\Q\) and admit an inert
rational prime. The recursive support in Theorem~\ref{th:fields87}
can be chosen with the same sparsity so that, simultaneously
for every subfield \(L\subseteq K\) of degree \(a\), the
following statements hold on \(A_L=\mathcal O_L[S^{-1}]\).
\begin{enumerate}
\item At any number of free arguments in \(A_L\), every
program enumerating a set of natural numbers has its number
of distinct outputs represented by one polynomial over
\(\mathcal O_L\) with exactly \(a+1\) witnesses. For predicates
one can have a unique witness tuple at every true input.
\item Every finite system of integer polynomial equations
with any number of free arguments and any number of witnesses
admits a single integer polynomial with \(a+1\) witnesses
having exactly the same number of solutions at each input.
The conversion is effective. For fixed \(K,L\) even the
degree in the witnesses can be bounded independently of the
system and its arities.
\item If \(L/\Q\) is Galois, a computably enumerable predicate
on tuples from \(A_L\) admits a definition with integer
coefficients if and only if it is invariant under
\(\operatorname{Gal}(L/\Q)\). In that case \(a+1\)
witnesses suffice with uniqueness. The uniqueness conclusion
for arbitrary predicates also holds with integer coefficients
when \(L\) has trivial automorphism group.
\end{enumerate}
\end{theorem}

Here and below a computable enumeration on algebraic inputs
uses the integral basis convention of Corollary~\ref{cor:algebraic87}.
The number of witnesses counts variables after specialisation
of all arguments. The number of solutions belongs to
\(\mathbb N\cup\{\aleph_0\}\). The support is infinite and
chosen for the construction. In particular with \(a=2,3\)
we get three and four witnesses on localised number rings.
For \(K=\Q(\sqrt[12]2)\), the quadratic example has Galois
group of order two and the cubic example has trivial
automorphism group.

\subsection{A pairing of degree six}

Hirvensalo's construction
\href{https://doi.org/10.1016/j.tcs.2026.116158}{in \emph{Theoretical
Computer Science} \textbf{1082} (2026), 116158, Section 4}
compares the sum of two powers by a real inequality and
by recovering a power modulo the common denominator. His
set \(\Lambda_\Pi\) in Definition~1 is the part of a finite
localisation in the unit interval. We use the full ring,
permit infinitely many primes and impose a condition on
their residue classes. For comparison, the construction
over the whole of \(\Q\) in Poonen~\cite{Poonen67} assumes
a non-density statement. We make no such assumption here.

\begin{lemma}\label{lem:pair87}
Let \(S\) consist of any primes eleven modulo twelve and
\(R=\Z[S^{-1}]\). The polynomial
\begin{equation}\label{eq:pairing87}
   J(X,Y)=\big((3X+1)^2+(3Y+1)^2\big)^3+(3Y+1)^2
\end{equation}
is injective on \(R^2\). The reduced denominator of its
value is the sixth power of the least common denominator
of the arguments. In particular \(J(x,y)\in\Z\) if and
only if \(x,y\in\Z\).
\end{lemma}
\begin{proof}
Write \(u=3x+1,\ v=3y+1,\ W=u^2+v^2\) and use primes on
letters for a second pair with the same value. At a prime
\(p\in S\) of denominator order \(e>0\), the order of \(W\)
is \(-2e\) because \(-1\) is a nonsquare. The order of
\(J\) is \(-6e\). This proves the denominator formula and
shows that the two pairs have the same denominator orders.
The equality gives
\[
                     W^3-(W')^3=(v')^2-v^2 .
\]
Multiply it by \(p^{6e}\). Cubing is an automorphism on
the units modulo \(p^{4e}\) since \(p\equiv2\bmod3\).
Thus \(p^{2e}(W-W')\equiv0\bmod p^{4e}\), and \(W-W'\)
is integral at \(p\). This proves \(W-W'\in\Z\).
If \(W\ge W'+1\), the left side exceeds \(W'\), whereas
the right side is at most \(W'\). Interchanging the pairs
rules out the opposite strict inequality. Hence \(W=W'\)
and the individual squares agree. Reduction modulo three
selects the positive choice of sign in \(u=\pm u'\)
and \(v=\pm v'\), proving equality of the pairs.
\end{proof}

\begin{corollary}\label{cor:fixed87}
One can choose \(S\) in Theorem~\ref{th:unit86} so that
on \(R^r\), for every \(r\ge1\), the degree in \(k\)
witnesses is \(2k\) for all the prescribed counts.
The same polynomial in one argument and \(k\) witnesses
works after polynomial substitution for that argument.
For ordinary integer arguments the homogeneous forms of
Corollary~\ref{cor:prime86} can likewise be reduced to
\(2k\) forms independently of \(r\).
\end{corollary}
\begin{proof}
Require \(q,A_j\equiv11\bmod12\) in \eqref{eq:primes86}.
The ratios are one modulo three by \eqref{eq:crt86} and
each denominator \(d_h\) is an odd square prime to three.
Thus all forms have the required class, and the old local
and counting arguments apply.
Use a binary tree of \(J\)'s to encode a tuple. To encode the
program and its arity as well, pair the resulting element
with an ordinary integer code for those two numbers. One
fixed program on a single reduced fraction searches through
rational tuples over \(R\) and codes for its preimage.
Injectivity makes the preimage unique when it exists. Run
the decoded program and copy its distinct outputs. Apply
Theorem~\ref{th:unit86} with just one argument to this
program. This preserves the entire point set at the coded
argument, including its geometric properties.
On integer arguments every code is integral, so the same
substitution works for the forms. The requirement on prime
divisors in that statement remains in force.
\end{proof}

The last construction can use a balanced tree. For \(r\)
leaves its degree in the free arguments before tagging is
at most \(6^{\lceil\log_2 r\rceil}\).
The reduction to one argument in this corollary is asserted
on rational inputs. The polynomial in Lemma~\ref{lem:pair87}
has not been used to test whether Gaussian inputs are rational.

\subsection{A single pairing polynomial for fields of bounded degree}
\label{subsec:cyclopair87}

At a complex embedding the two summands in a power sum can
nearly cancel. We choose the exponent so that the sum has
more cyclotomic factors than there are archimedean places.
One factor then avoids cancellation at every such place.
We use this observation first on each input pair and then
on the difference of the two output powers. The estimates
are elementary and give explicit exponents.

\begin{theorem}\label{th:cyclopair87}
Fix an integer \(n\ge1\). Let \(b\) be odd and positive with
more than \(n\) positive divisors, for instance \(b=3^n\).
Let \(\ell>1\) be odd with all prime factors greater than
\(\max(3,n+1)\). Require
\begin{equation}\label{eq:reserve87}
  \sum_{\substack{j\mid\ell\\j\notin J}}\varphi(j)\ge6b
  \quad\text{whenever }1\in J\subseteq\{j:j\mid\ell\},
                    \quad |J|\le n+1 .
\end{equation}
Take \(A:=2^a>n\) and \(m:=Ab\), with
\[
                 A\ge16\log_2(4b\ell).
\]
For every number field \(K\) of degree at most \(n\), let
\(\mathcal S_K\) consist of the prime ideals \(\mathfrak p\)
not over three for which \(Q:=N\mathfrak p\) satisfies
\begin{equation}\label{eq:psupport87}
        \nu_2(Q-1)\le a,\qquad \gcd(\ell,Q(Q-1))=1.
\end{equation}
The integer polynomial
\[
  F(x,y):=\big((1+3x)^m+(1+3y)^m\big)^\ell+(1+3y)^m
\]
is injective on \(\mathcal O_{K,S}^2\) for every
\(S\subseteq\mathcal S_K\), including infinite subsets.
Here \(\mathcal O_{K,S}\) consists of elements integral
outside \(S\).

The natural density of \(\mathcal S_K\) among prime ideals is
at least
\begin{equation}\label{eq:idealdens87}
                 1-\frac nA-\sum_{q\mid\ell}\frac n{q-1},
\end{equation}
where \(q\) runs over primes. There is also one set of
rational primes, independent of \(K\), of natural density
at least
\begin{equation}\label{eq:ratdens87}
          1-\frac{2n}A-\sum_{q\mid\ell}\frac{n(n+1)}{2(q-1)}
\end{equation}
such that every prime above this set belongs to
\(\mathcal S_K\) in each of the fields. Both lower bounds
can be made arbitrarily close to one.
\end{theorem}

\begin{proof}
Write \(d:=[K:\Q]\), \(V:=S\cup V_\infty\). At a finite
place use the absolute value
\( |t|_{\mathfrak p}:=(N\mathfrak p)^{-\operatorname{ord}_{\mathfrak p}(t)/d}\).
At an infinite place \(w\) take the usual modulus in the
chosen embedding raised to \(\omega_w:=[K_w:\mathbb R]/d\).
Thus \(\sum_{w\mid\infty}\omega_w=1\), and the product
formula gives
\[
          \prod_{w\in V}|t|_w\ge1
                \qquad (0\ne t\in\mathcal O_{K,S}).
\]
In every product below all but finitely many finite factors
equal one, since the elements under consideration are fixed
and nonzero.

Suppose two pairs have the same image. For \(i=1,2\) put
\[
    u_i:=1+3x_i,\qquad v_i:=1+3y_i,\qquad
    W_i:=u_i^m+v_i^m .
\]
All \(u_i,v_i\) are nonzero since they are one modulo three
at every prime over three. A root of \(Z^m=-1\) has order
divisible by \(2^{a+1}\), so its degree is at least
\(2^a>n\). Thus both \(W_i\) are nonzero. Also \(K\)
contains no nontrivial \(\ell\)-th root of unity, since
\(q-1>n\) for every prime \(q\mid\ell\).

If \(W_1^\ell=W_2^\ell\), it follows that \(W_1=W_2\), then
\(v_1^m=v_2^m\) and \(u_1^m=u_2^m\). Both ratios are roots
of unity congruent to one modulo \(3\mathcal O_K\), by
integrality of the roots of unity and the congruences at all
primes over three. For a nontrivial such root \(\xi\), the
absolute norm of \(1-\xi\) would be at least \(3^d\) and at
most \(2^d\). Thus the pairs coincide. This also handles
\(3\mid m\), without any separability assumption modulo three.

Assume henceforth that
\begin{equation}\label{eq:collision87}
            0\ne W_1^\ell-W_2^\ell=v_2^m-v_1^m.
\end{equation}
Write
\[
 \begin{aligned}
   h_{iw}&:=\max(|u_i|_w,|v_i|_w),&
          H_i&:=\prod_{w\in V}h_{iw},\\
   h_w&:=\max(h_{1w},h_{2w}),& H&:=\prod_{w\in V}h_w,\\
   M_w&:=\max(|W_1|_w,|W_2|_w),& M&:=\prod_{w\in V}M_w .
 \end{aligned}
\]
These products are at least one. Moreover \(v_2-v_1\)
is a nonzero element of \(3\mathcal O_{K,S}\). The product
formula and the triangle inequality give
\begin{equation}\label{eq:lowerpair87}
                3\le\prod_{w\in V}|v_2-v_1|_w\le2H .
\end{equation}
For \(h_w=h_{iw}\) we have \(M_w\ge |W_i|_w\). The other
pair, indexed by \(i'\), satisfies
\(|W_{i'}|_w\le c_w h_{i'w}^m\) with \(c_w=1\) at finite
places and \(c_w=2^{\omega_w}\) otherwise. Hence
\[
 \frac{M_w}{h_w^m}
 \ \ge\ \frac{|W_1 W_2|_w}{c_w(h_{1w}h_{2w})^m}.
\]
Taking products gives
\begin{equation}\label{eq:combinepair87}
                   H^m\le 2M(H_1 H_2)^m.
\end{equation}

We next bound \(H_i\) for each \(i\). Write
\(\Phi_j(X,Y):=Y^{\varphi(j)}\Phi_j(X/Y)\) for the
homogeneous cyclotomic polynomial. We have
\[
            W_i=\prod_{j\mid b}\Phi_{2j}(u_i^A,v_i^A).
\]
At each infinite place choose a root of \(Z^b=-1\) nearest
to the quotient of the smaller of \(u_i^A,v_i^A\) in modulus
by the larger, with arbitrary choices in ties. There are
more available orders \(2j\) than places. Fix one order
\(2j\) never chosen for this pair, put \(e:=\varphi(2j)\)
and \(C_i:=\Phi_{2j}(u_i^A,v_i^A)\).
Distinct roots have distance at least
\(2\sin(\pi/b)\ge4/b\), so the quotient is at distance at
least \(2/b\) from every root of order \(2j\). Inversion
preserves the order of a root. Factoring the larger entry
out of each linear form therefore gives
\[
          |C_i|_w\ge b^{-e\omega_w} h_{iw}^{Ae}
                        \qquad(w\mid\infty).
\]

At an odd prime in \(S\), normalise the two entries
\(u_i,v_i\) by dividing by the one of larger absolute value.
Their \(m\)-th powers cannot sum to zero in the residue
field. Indeed a solution would give an element of order
divisible by \(2^{a+1}\), contrary to \eqref{eq:psupport87}.
Every homogeneous factor then has unit value after this
normalisation.
At a dyadic prime let \(e_0:=\operatorname{ord}_{\mathfrak p}2\).
If the normalised sum vanishes in the residue field, the
normalised quotient \(t\) satisfies \(t^b\equiv1\bmod\mathfrak p\)
since the \(A\)-th power is a field automorphism there.
Repeated squaring gives
\[
       \operatorname{ord}_{\mathfrak p}(t^{Ab}-1)
          \ge\min(A,e_0+1)=e_0+1.
\]
Indeed a positive order \(j_0\) of \(z-1\) increases to at
least \(\min(2j_0,j_0+e_0)\) for \(z^2-1\), and
\(A>n\ge e_0\). Thus \(t^{Ab}+1\) has order exactly \(e_0\).
Every normalised factor is integral, so each has order at
most \(e_0\). The dyadic loss over all places is at most
a factor of two. Since \(W_i/C_i\) is a nonzero \(S\)-integer,
we conclude that
\[
 M\ge\prod_{w\in V}|W_i|_w\ge\prod_{w\in V}|C_i|_w
       \ge \frac{H_i^{Ae}}{2b^e},
       \qquad H_i^A\le 2bM .
\]
Combining this with \eqref{eq:combinepair87} gives
\begin{equation}\label{eq:innerpair87}
              H^A\le(2M)^{1/b}(2bM)^2\le8b^2M^3 .
\end{equation}

Finally, at each infinite place choose an \(\ell\)-th
root of unity nearest to the quotient of the smaller of
\(W_1,W_2\) in modulus by the larger. Let \(J\) consist of
the orders chosen, together with one. Set
\[
  R:=\sum_{\substack{j\mid\ell\\j\notin J}}\varphi(j),
  \qquad
  C:=\prod_{\substack{j\mid\ell\\j\notin J}}\Phi_j(W_1,W_2).
\]
The same distance estimate gives
\(|C|_w\ge\ell^{-R\omega_w} M_w^R\) at infinity. At finite
places in \(S\) the absolute value is exactly \(M_w^R\).
Indeed the only possible residue root of \(Z^\ell=1\) is
one, and it is simple by \eqref{eq:psupport87}. Its factor
has already been omitted from \(C\). The complementary
product is a nonzero \(S\)-integer by \eqref{eq:collision87}.
Consequently
\[
        (M/\ell)^R
       \le\prod_{w\in V}|W_1^\ell-W_2^\ell|_w
       \le 2H^m .
\]
Using \eqref{eq:innerpair87} and \(R\ge6b\) gives
\[
        H^{A/2}\le H^{A-3m/R}
           \le 8b^2\ell^3\,2^{3/R}
           \le(4b\ell)^3 .
\]
Thus \(H\le2^{3/8}<3/2\), contradicting
\eqref{eq:lowerpair87}. The proof uses the actual
coordinates, so no finiteness or effectivity assertion
about points of bounded projective height is needed.

For the density assertions we use the Chebotarev density
theorem in its natural density form, for instance
\href{https://aareyanmanzoor.github.io/assets/articles/lagarias-odlyzko.pdf}
{Lagarias and Odlyzko, \emph{Effective Versions of the
Chebotarev Density Theorem}, (1.1)}.
Up to finitely many primes, \(Q\equiv1\bmod t\) means
complete splitting in \(K(\zeta_t)/K\), of degree at least
\(\varphi(t)/n\). Taking \(t=2^{a+1}\) and the distinct
primes dividing \(\ell\) gives \eqref{eq:idealdens87}.
The set has a natural density by applying the same theorem
to the compositum.

For the common rational set omit the primes dividing
\(6\ell\) and all primes \(p\) with
\(p^f\equiv1\bmod t\) for some such \(t\) and \(1\le f\le n\).
Every residue degree is at most \(n\). Modulo a prime \(q\)
dividing \(\ell\), at most \(\sum_{f=1}^n f=n(n+1)/2\)
unit classes are lost. Modulo \(2^{a+1}\) the order is a
power of two and hence divides \(2^{\lfloor\log_2 n\rfloor}\)
if it is at most \(n\). The unit group is the product of a
group of order two and a cyclic group, so at most \(2n\)
classes are lost. Prime densities in arithmetic progressions
give \eqref{eq:ratdens87}.

To realise the hypotheses, choose a prime
\(q>\max(6b+1,n+1)\) and put \(\ell=q^{n+1}\).
At least one positive power of \(q\) is missing from \(J\),
contributing at least \(q-1\) to the sum in
\eqref{eq:reserve87}. The product of \(n+1\) distinct primes
above the same bound also works. All these primes can be
taken arbitrarily large and outside any prescribed finite
set. Then \(a\) can be taken arbitrarily large. This proves
both assertions on approximation to density one.
\end{proof}

For example, take \(n=2\), \(b=9\), \(\ell=59^3=205379\),
and \(A=512\). The three nontrivial divisors of \(\ell\)
have totients at least \(58>54\), and \(4b\ell<2^{23}\).
Thus the same polynomial with \(m=4608\) works in all
quadratic fields. The common rational support has density
at least \(1-4/512-3/58>0.94\).

\subsection{One support for pairing and for counting}
\label{sec:common87}

We prove Theorem~\ref{th:compress87}. Use
Theorem~\ref{th:cyclopair87} with degree bound \(d^2\), which includes
the compositum of any two conjugates of \(K\). We explain
why its congruences can be imposed even if the Frobenius
class already fixes part of the two-primary residue.

Let \(f\) and the reduced class \(\lambda\bmod f\) be
as in the proof of Theorem~\ref{th:fields87}. Choose an odd
integer \(c>1\) in this class. Choose the odd primes dividing
the outer exponent in the pairing theorem outside \(f\),
each greater than \(d^2+1\). Prescribe a primitive residue
modulo each of them. For \(1\le j\le d^2\) the \(j\)-th
power of this residue is never one. Take the two-adic
order \(a_0\) of the inner exponent sufficiently large that
\[
               a_0\ge\max_{1\le j\le d^2} v_2(c^j-1).
\]
Increase it further as required in the pairing theorem.
Prescribe \(p\equiv c\bmod 2^{a_0+1}\). Then
\(v_2(p^j-1)\le a_0\) for every listed \(j\).
By the Chinese remainder theorem these choices extend the
original class. Remark~\ref{rem:classes87} permits all of
them in the prime construction. Omit two and three.
We obtain a single integer polynomial \(J_*\) inducing an
injection on the square of every such localised compositum. The density assertion in the pairing
theorem concerns the \emph{available} primes. The support
finally inverted in Theorem~\ref{th:fields87} is sparse.

Write \(J_r\) for a fixed binary iteration on \(r\) arguments,
with \(J_1\) the identity. It commutes with every embedding
into the normal closure. For \(\mathbf t\in A_L^r\),
\begin{equation}\label{eq:fieldgenerated87}
                     \Q(J_r(\mathbf t))=\Q(\mathbf t).
\end{equation}
Indeed a Galois element fixing the code must fix the tuple
by the injection on the compositum of \(K\) with its image.
Here we work inside the normal closure. The reverse inclusion
of stabilisers is immediate. For programs on \(A_L\), search
the enumerated tuples for the unique preimage of a supplied
code. Applying Corollary~\ref{cor:algebraic87} to this unary
program proves part (i). If there are no free arguments, specialise one dummy argument
to zero. The same argument for trivial
automorphism group proves the last assertion of part (iii).
In particular the multiplication of the old bound by the
free arity is unnecessary.

\subsection{An integer equation that preserves multiplicities}

The unit construction gives a useful way to select a field
embedding. In the following lemma all embeddings fix \(\Q\).
All fields used as sources are subfields of \(L\).

\begin{lemma}\label{lem:branch87}
Fix a subfield \(M\) of degree \(h\), an integral basis
\(1,\omega_2,\ldots,\omega_h\) and a program which, at
\(c_0\in A_M\), enumerates distinct natural numbers, in
number \(n_M(c_0)\). One can construct an integer polynomial
in the argument \(c\) and \(a+1\) witnesses whose solution
count on \(A_L\) equals
\begin{equation}\label{eq:sum87}
 \sum_{\substack{\sigma:M\hookrightarrow L\\c\in\sigma(A_M)}}
                                n_M(\sigma^{-1}c).
\end{equation}
For a fixed finite list of such fields the witness sets for
the polynomials can be made disjoint, with a degree bound
in the witnesses independent of the programs.
\end{lemma}

\begin{proof}
Choose integral primitive generators \(\theta_M\) with pairwise
disjoint sets of conjugates by integer translation. Choose the
prime \(l\) of Theorem~\ref{th:fields87} to avoid the discriminant
of the product of their distinct minimal polynomials. Make this finite exclusion
once for all subfields of \(K\) before building the support.
Use \(a-1\) additional witnesses \(b_2,\ldots,b_a\). Form the
arguments
\[
          c-\sum_{j=2}^h b_j\omega_j,\quad
          b_2,\ldots,b_h,\quad b_{h+1},\ldots,b_a .
\]
Take \(k=2\) in \eqref{eq:fields87}. The program checks that
the last \(a-h\) entries vanish, reconstructs \(c_0\)
from the first \(h\) coordinates in the chosen basis and
runs the given program. In the two remaining witnesses
\(Z,V\), replace \(VU-1\) by
\[
                         (V-\theta_M)U-l .
\]
Use the product of this expression over the \(h\) embeddings
of \(M\) into the normal closure, fixing the variables.
The coefficients are rational algebraic integers.

On every branch \(U\equiv1\bmod l\), also in the normal
closure with \(S\) inverted, by the explicit multiples of
\(\Delta\) in the shifts and in \(w-1\). Thus a zero requires
\(V\equiv\sigma(\theta_M)\bmod l\). Since \(V\) belongs to
\(L\), any automorphism of the normal closure fixing \(L\)
would give the same congruence with the moved root. Distinct
roots remain distinct at every place above \(l\). Hence
\(\sigma(M)\subseteq L\), and no other branch, even for
another field on the list, can vanish at this tuple.

Now \(U\) divides \(l\) in \(A_L\) and is one modulo \(l\),
so it is a unit. Changing the final coordinate from \(V\)
to \(1/U\) recovers the original equation of
Theorem~\ref{th:fields87}. This change is bijective on
the solutions of this branch, with inverse given by
\(V=\sigma(\theta_M)+l/U\). All arguments of the program
must be rational. They are the unique coordinates in the
transported basis with the padding set to zero. They exist
precisely for \(c\in\sigma(A_M)\), since
\(A_L\cap\sigma(M)=\sigma(A_M)\). The resulting count is
\eqref{eq:sum87}. Finally a single universal program with
an extra constant index argument can serve all programs
in the proof. Its polynomial degree is fixed before the
index is specialised.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:compress87}]
For (ii) write a point of the system as
\((\mathbf t,\mathbf y)\), with \(\mathbf t\) free.
Take one representative \(M\subseteq L\) of each isomorphism
class of subfields. The list is finite and effective by the
subgroup correspondence in a normal closure. In \(A_M\)
enumerate all solutions \((\mathbf u,\mathbf v)\) of the
given system such that
\(\Q(\mathbf u,\mathbf v)=M\). Keep just the least pair
in each \(\operatorname{Aut}(M/\Q)\)-orbit in a fixed
computable order. These tests are finite. At code
\(c_0=J_r(\mathbf u)\) output a natural number encoding the
entire retained pair. Use Lemma~\ref{lem:branch87} for this
program with \(c=J_r(\mathbf t)\), and multiply the polynomials
for the representative fields.

A contribution in \eqref{eq:sum87} is a retained pair with
an embedding \(\sigma\) satisfying
\(\sigma J_r(\mathbf u)=J_r(\mathbf t)\). Injectivity
gives \(\sigma\mathbf u=\mathbf t\). Thus it yields the
solution \(\mathbf y=\sigma\mathbf v\). Conversely the field
generated by any point is isomorphic to exactly one listed
field. Pulling the point back by any such isomorphism and
choosing the least pair gives the same representative.
There is exactly one embedding carrying that representative
to the specified point, because its coordinates generate
the field. This gives a bijection of the indexing sets
for the two counts. Disjointness in the lemma makes the
product count their sum. In the case of no free arguments
one inserts a dummy argument fixed at zero.
All field lists and the number of factors in the product
are fixed by \(K,L\). The input code involves no witness
variable. This proves the degree bound.

For (iii), invariance is necessary since automorphisms
preserve integer equations and \(A_L\). In the preceding
enumeration dispense with \(\mathbf v\). For a tuple in
\(A_M\), enumerate acceptance by the given predicate on
\(A_L\), requiring generation of \(M\) and choosing the
least representative as before. Every embedding of a
subfield in \(L\) extends to an automorphism of \(L\) by
normality and separability. Hence acceptance is independent
of the embedding. The same bijection counts each accepted
tuple exactly once.
\end{proof}

\begin{example}\label{ex:tworoots87}
At the rational argument \(t=2\) in \(L=\Q(\sqrt2)\),
the equation \(y^2=t\) has two solutions. There is just
one orbit of pairs. Its generated field has two embeddings,
giving two contributions in \eqref{eq:sum87}. At \(t=1\)
there are two orbits, each defined over \(\Q\) with a
single embedding. Counting all embeddings of the ambient
field in the second case would incorrectly give four.
\end{example}

The script \path{verification87/units87.py} checks the
denominator and injectivity claims on \(42025\) rational
pairs. It also checks \(2401\) pairs in \(\Q(\sqrt2)\)
with inner and outer exponents eight and seven at the inert
prime eleven, using the real argument of
Lemma~\ref{lem:pair87} at the two embeddings. On a finite
conjugation-stable list it compares the direct square-root
counts with the sums over embeddings. These checks do not
construct the infinite support or replace the proof.

\subsection{Two consequences of the pairing argument}

\begin{corollary}\label{cor:finiteprimes87}
Fix a degree bound \(D\ge1\), a finite set \(T\) of rational
primes and \(\epsilon>0\). There is an effective choice
(for rational \(\epsilon\)) of a set \(P\supseteq T\) of
rational primes of natural density greater than \(1-\epsilon\)
and of one integer polynomial injective on the square of
\[
 \{x\in\overline{\Q}:[\Q(x):\Q]\le D,\quad
                          x\text{ integral outside }P\}.
\]
The four entries of a putative collision may lie in different
fields. For a tuple from a single field, the code and the
tuple generate the same field provided the tuple generates
a field of degree at most \(D\). In particular there is a
pairing on the entire ring of integers of each number field,
and on each of its finite localisations.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{th:cyclopair87} with \(n=D^4\), and
replace three in the two affine changes of variables by
any odd prime \(p_0\notin T\). Exclude \(p_0\) in place
of three. The root of unity comparison still holds, and
the lower bound \(3\) in \eqref{eq:lowerpair87} becomes
\(p_0\ge3\). Use the common rational support of the proof,
including two if needed. Choose the primes dividing \(\ell\)
larger than every \(p^n\) for \(p\in T\), with the sum in
\eqref{eq:ratdens87} less than \(\epsilon/2\). Then choose
\(a\) sufficiently large for that density bound and for
the orders of \(p^j-1\) at two for every \(p\in T\) and
\(1\le j\le n\). Thus no prime of \(T\) is lost. A collision
would occur inside the field generated by the four entries,
of degree at most \(D^4\). The code belongs to that field
although it need not have degree at most \(D\). For tuples
in one field use the stabiliser argument of
\eqref{eq:fieldgenerated87} in the compositum with a conjugate.
A finite set of prime ideals lies over a finite \(T\), and
one can always restrict the injection to a subring.
\end{proof}

\begin{corollary}\label{cor:manyK87}
Let \(K_1,\ldots,K_v\) be a finite list of number fields.
Suppose the Galois group of the compositum of their normal
closures has an element acting as a single cycle on the
embeddings of each \(K_i\). One support \(S\) suffices in
Theorem~\ref{th:compress87} for all the fields and their
subfields, with the witness count given by the degree of the
field in use plus one.
\end{corollary}
\begin{proof}
Use the conjugacy class of the specified element in the
compositum and use the conductor of its maximal abelian
subfield. In the prime selection of Theorem~\ref{th:fields87}
this merely changes the fixed extension and conjugacy class
in the theorem of Frei and Tinkov\'a. Each selected
unramified prime is inert in every \(K_i\). Take the maximum
degree for the translate bound and its square for the pairing.
Avoid the finitely many discriminants of all the required
generators and their pairwise resultants for nonconjugate
generators when choosing \(l\). The lists of rational points
in the construction are identical for every field, and
rationality is proved separately in each field. The argument
of Lemma~\ref{lem:branch87} is then applied within the field
in use. For example \(\Q(\sqrt2)\) and \(\Q(\sqrt3)\)
admit the simultaneous choice by taking the element
negating both square roots. Their biquadratic compositum
has no four-cycle on its embeddings.
\end{proof}

\section[Height at bounded prime support]{A height bound with a bounded number of prime divisors}
\label{sec:smallrad36}

We need a uniform estimate while the primes in a unit equation
vary. The number of primes can be held fixed during each search.
R.~Zhang~\cite{ZRad36} gives a stronger result without this
restriction. H.~Pasten~\cite[Theorem 1.1]{Pasten36} gives a
quantitative improvement. We include a proof of just the special
case needed here. It uses Zhang's interpolation by finite
differences and Pasten's weighted evaluation set, determinant
and congruence corrections~\cite[Lemmas 2.1, 3.1 and \S5]{Pasten36}.
We keep the interpolation dimension fixed, so a fixed number
of boxes suffices for all the rounding errors. This avoids any
estimate for a product of valuations. A finite trigonometric
polynomial will suffice to choose the interpolation prime.

\begin{lemma}\label{lem:rad36}
Fix \(s\ge1\) and \(\varepsilon>0\). For coprime positive
integers \(a,b\) put \(c=a+b\), \(R=\operatorname{rad}(abc)\)
and \(H=\log c\). If \(\omega(abc)\le s\), then
\[
                         H<R^\varepsilon
\]
for all sufficiently large \(R\), uniformly in the primes.
Consequently \(H\le X^{o(1)}\) uniformly when
\(\omega(abc)\le s\) and all primes of \(abc\) are at most \(X\).
In particular the absolute values of the prime exponents in
rational solutions of \(u+v=1\) supported on any such set of
at most \(s\) primes are bounded by \(X^{o(1)}\).
\end{lemma}

\begin{proof}
Take \(0<\varepsilon\le1\) and fix an integer
\(m>3000/\varepsilon\). We first establish the interpolation
estimate with this fixed \(m\). Multi-indices are nonnegative,
\(|y|=\sum_i y_i\), and \(w^y=\prod_i w_i^{y_i}\), with
\(0\le i<m\).

\paragraph{An evaluation set.}
For a prime \(q\) and integers \(v_i\equiv i\bmod m\),
\(|v_i|\le mq/2\), set
\[
 D=(m+1)q,\qquad K=(m+2)q,\qquad
 V=\{(x,y)\in\Z\times\mathbb N^m:
          |y|\le K,\ 0\le mqx+v\cdot y<K\}.
\]
Write \(\mathcal V\) for \(V\) together with its translate
by one in the \(x\)-direction. Give \(x\) weight \(q\) and
each \(y_i\) weight one. Evaluation on \(V\) is injective on
rational polynomials of weight less than \(D\).

Indeed, suppose such a nonzero polynomial \(P\) vanishes on \(V\).
On the larger set given by \(y\ge0,\ mqx+v\cdot y\ge0\),
its values have bounded denominators and some value is nonzero,
by first varying \(x\) and then the \(y_i\).
Scale \(P\) so these values are integral and at least one
is prime to \(q\). On \(\F_q[u,T_0,\ldots,T_{m-1}]\) define
a linear functional by sending \(u^jT^y\) to zero unless
\(j\equiv v\cdot y\bmod mq\), in which case use
\[
                 P((j-v\cdot y)/(mq),y)\bmod q .
\]
This functional is nonzero. For nonnegative \(a_i\equiv v_i\bmod mq\)
consider the ideal
\[
 I=(u^m-1,\ u^{a_i}T_i-1\ (0\le i<m)).
\]
Multiplication of a monomial by \(u^{mq}-1\) gives a
first difference in \(x\) under the functional. Each factor
\(u^{a_i}T_i-1\) gives a difference shifting \(y_i\) by one
and \(x\) by \((a_i-v_i)/(mq)\). These operations preserve
the support congruence and lower polynomial weight by at
least \(q\) and one, respectively, before reduction.
Since \((u^m-1)^q=u^{mq}-1\), any product of \(K\)
generators has enough such differences to annihilate \(P\),
even after leaving at most \(q-1\) factors of \(u^m-1\)
unpaired with a full block. Thus the functional kills \(I^K\).

With subscripts read cyclically, the same ideal is generated by
\(T_0-1\) and the \(uT_i-T_{i-1}\). Both presentations
impose \(u^m=1\) and \(T_i=u^{m-i}\) and follow from them.
The \(T_i\) therefore span the quotient by \(I\).
Reducing coefficients successively modulo \(I\) shows that
modulo \(I^K\) it suffices to take one \(T_i\) times fewer than
\(K\) of the latter generators. Every monomial so obtained
has \(j<K\) and \(|y|\le K\). Whenever the support congruence
holds it evaluates at a point of \(V\). This would make
the functional zero, proving injectivity.

\paragraph{The determinant estimate.}
Call a rational number a \(Q\)-unit if its numerator and
denominator are prime to the integer \(Q\ge2\). Suppose
\(z,w_i\) are \(Q\)-units with \(z\ne1\) and
\[
 z\equiv1\bmod Q^q,\qquad
 \rho_i w_i\equiv\rho_*\bmod Q ,
\]
where the \(\rho_i,\rho_*\) are positive integer \(Q\)-units
at most \(\exp(t)\), with \(0\le t\le\log Q\).
Let \(h\) be the logarithm of the largest absolute entry
of the primitive integral vector proportional to
\((z^x w^y)_{(x,y)\in\mathcal V}\). We claim that
\begin{equation}\label{eq:radheight36}
              \frac{\log Q-t}{2}
                \le \frac hD+\frac{t}{m+1}+O_m(1).
\end{equation}
Write \(n=x+\lceil K/2\rceil\), so \(0\le n=O(D)\)
on \(\mathcal V\). The primitive entries are
\(b_{x,y}=\gamma z^n w^y\) for a single \(Q\)-unit
\(\gamma\), by primitivity. With columns indexed by \(\mathcal V\) and
multi-index binomials denoting products, take integral rows
\[
 \begin{aligned}
 A_{r,\nu}&=\binom nr\binom y\nu
                 &&(qr+|\nu|<D),\\
 B_\beta&=b_{x,y}\binom y\beta
                 \rho_*^{K-|y|}\rho^{y-\beta}
                 &&(|\beta|<D/2).
 \end{aligned}
\]
In the second row set an entry to zero unless \(y\ge\beta\).
Put \(f_i=\rho_iw_i/\rho_*\). A rational relation would give
\(P(x,y)+z^n f^y G(y)=0\), with \(P\) of weight less than
\(D\) and \(G\) of degree less than \(D/2\). Subtracting
\(z\) times this equation from its translate in \(x\) shows
that \(P(x+1,y)-zP(x,y)\) vanishes on \(V\). It is identically
zero, so comparison of top weights gives \(P=0\), and then
\(G=0\) by injectivity. The binomial bases in the two rows
imply independence.

Take a nonzero square minor using all rows. By the binomial
theorem each \(B_\beta\) is a sum of rows
\[
  \gamma\rho_*^{K-|\beta|}w^\beta
  \binom{\nu}{\beta}(z-1)^r(f-1)^{\nu-\beta} A_{r,\nu}
                 \qquad(r\ge0,\ \nu\ge\beta)
\]
where we extend the formula for \(A_{r,\nu}\) to all weights.
The sum truncates on the finite column set. Subtract the terms
of weight less than \(D\), using coefficients with denominators
prime to \(Q\). The remaining row is divisible by \(Q^{D-|\beta|}\)
in this localisation. Thus the original integral determinant
is divisible by \(Q^{\sum_\beta(D-|\beta|)}\).

There are \(\asymp_m D^m\) rows of the second kind and
\(O_m(D^m)\) of the first, since \(r\le m\) there.
The entries of the first kind are at most \(\exp(O(D))\),
and those of the second at most
\(2^K\exp(h+(K-|\beta|)t)\) in absolute value.
The determinant expansion, with \(N_1\) the number of second
rows, gives
\[
 \sum_\beta (D-|\beta|)(\log Q-t)
       \le N_1(h+qt)+O_m(DN_1).
\]
Here the logarithm of the factorial of the matrix size is
\(O_m(N_1\log D)\). This proves~\eqref{eq:radheight36}.

\paragraph{Congruences from a large triple.}
We allow any upper bound \(W\ge\log R\) to handle small
radicals at the same time. Suppose that along a sequence
with \(W\to\infty\) we have \(H\ge\exp(\varepsilon W)\).
Arrange \(a\le b\), let \(\alpha_k\) run through the at most
\(s\) primes of \(ab\), and write
\[
 z=-a/b=-\alpha^{e},\qquad A=\max_k|e_k|,\qquad
 (H-\log2)/W\le A\le H/\log2 .
\]
The lower bound follows from \(b\ge c/2\).
Set
\[
 d=\lfloor H/(2W)\rfloor,\quad
 Q_0=\prod_{p\mid c}p^{\lfloor v_p(c)/d\rfloor},\quad
 G=\min\{(\log A)/4,(\log Q_0)/2\}.
\]
Then \(Q_0^d\mid c\), and
\(H-dW\le d\log Q_0\le H\), hence \(W\le\log Q_0\le3W\)
for large \(W\). In particular \(G\ge\varepsilon W/8\).

For \(1\le j<\sqrt A\) round the components of \(je/A\)
to form an integral vector \(b(j)\). Partition the error
vectors \(b(j)-je/A\) into \(O_{m,s}(1)\) boxes of side
at most \(1/m\). Group the pairs
\[
                (j,\rho),\qquad 1\le\rho\le Q_0\exp(-G),
\]
by box and by the residue of \(\rho\alpha^{b(j)}\) modulo
\(Q_0\). One group has
\(N\gg_{m,s}\sqrt A\exp(-G)\ge c_{m,s}A^{1/4}\) members
for some \(c_{m,s}>0\). Its \(j\)'s are distinct, since for
fixed \(j\) the allowed \(\rho\)'s are distinct modulo \(Q_0\).
Their gcd with \(Q_0\) is the same for all \(\rho\), as
\(\alpha^{b(j)}\) is a unit there. Divide all corrections
\(\rho\) and \(Q_0\) by this common gcd, calling the new modulus
\(Q\) and keeping \(\rho\) for the new corrections. We now have
\[
 Q^d\mid c,\qquad 1\le\rho\le Q\exp(-G)=\exp(t),\qquad
 \rho\alpha^{b(j)}\ \text{constant and invertible modulo }Q .
\]

\paragraph{Choosing \(q\).}
Let \(J\) denote the selected set of \(j\)'s. We need a prime
\(d/4<q\le d\) for which the classes \(qj/A\) meet every open
arc of radius \(\xi=1/(4m)\) in \(\mathbb R/\Z\).
Here is a direct second moment argument. For fixed \(h\ge1\) put
\(S_h(r)=\sum_{j\in J}\exp(2\pi\mathrm i hrj/A)\).
Orthogonality over a period and periodicity give
\[
        \sum_{1\le r\le d}|S_h(r)|^2\le (A+d)hN ,
\]
since each \(j\) has at most \(h\) matches modulo \(A\)
after multiplication by \(h\).
Fix an integer \(L>1/\xi^2\). Except for
\(O_m((A+d)/N)\) integers \(r\le d\), all
\(|S_h(r)|<N/(4L)\) for \(1\le h<L\). For these good \(r\)
and every real \(\theta\), expansion of the square gives
\[
 \frac1N\sum_{j\in J}
 \frac1L\left|\sum_{h=0}^{L-1}
       \exp(2\pi\mathrm i h(rj/A-\theta))\right|^2
                    >\frac12 .
\]
Outside the indicated arc about \(\theta\), the individual
normalised squares are at most \(1/(4L\xi^2)\), by the
geometric sum formula. Thus no such arc is empty.

There are \(\gg d/\log d\) primes in \((d/4,d]\).
For completeness, writing \(\vartheta(n)=\sum_{p\le n}\log p\),
the primes between \(\lceil n/2\rceil\) and \(n\), excluding the
lower endpoint, divide \(\binom n{\lfloor n/2\rfloor}\).
Iteration gives \(\vartheta(n)\le2n\log2+O(\log n)\).
The same binomial is at least \(2^n/(n+1)\), and its valuation
at \(p\) is at most \(\lfloor\log n/\log p\rfloor\) by the
factorial formula. Hence
\(\vartheta(n)\ge n\log2-O(\sqrt n\log n)\) upon removing
higher prime powers. The asserted count follows by subtraction.
The exceptional integers are \(o(d/\log d)\), since
\(A/d=O(W)\), \(\log d=O(\log A)\) and
\(W=O_\varepsilon(\log A)\). The required prime therefore exists.

\paragraph{Final height comparison.}
Fix one selected pair \((j_*,\rho_*)\). For \(0\le i<m\)
choose a selected pair \((j_i,\rho_i)\) with
\(q(j_i-j_*)/A\) within \(\xi\) of \(i/m\) modulo one.
Set \(\lambda_i=(j_i-j_*)/A\) and
\(w_i=\alpha^{b(j_i)-b(j_*)}\).
We can choose \(v_i\equiv i\bmod m\) with
\[
           |\lambda_i-v_i/(mq)|\le1/(4mq).
\]
Since \(|\lambda_i|\le A^{-1/2}\), we have \(|v_i|\le mq/2\)
eventually. The selected congruences give
\(\rho_iw_i\equiv\rho_*\bmod Q\), and \(z-1=-c/b\)
is divisible by \(Q^q\) since \(q\le d\).

On \(\mathcal V\) the range of \(x+\lambda\cdot y\)
has length at most \(1+K/(mq)+K/(2mq)\le4\).
The exponent of \(\alpha_k\) in \(|z^xw^y|\) equals
\[
       e_k(x+\lambda\cdot y)+
           \sum_i y_i\big(b_k(j_i)-b_k(j_*)-\lambda_i e_k\big).
\]
The summands in parentheses are bounded in modulus by \(1/m\)
by the common box. Thus the range of this exponent has
length at most \(4|e_k|+2K/m\).
Subtracting each minimum exponent gives primitive integral
coordinates up to signs. Consequently
\[
               h\le4\log(ab)+2KW/m\le8H+2KW/m .
\]
Since \(H/q\le12W\) eventually, \(K/D\le2\) and
\(t\le3W\), inequality~\eqref{eq:radheight36} now yields
\[
 \varepsilon W/16\le G/2
      \le 103W/m+O_m(1).
\]
This contradicts the choice of \(m\).

Taking \(W=\log R\) gives the first assertion. Taking
\(W=s\log X\ge\log R\) and allowing arbitrarily small
\(\varepsilon>0\) gives the second, even for bounded \(R\).
Clearing denominators in \(u+v=1\),
removing the common factor and rearranging signs gives such
a coprime triple. Every prime exponent of \(u,v\) is bounded
in absolute value by \((\log c)/\log2\).
\end{proof}

For an actual computation on a given finite support one may
instead use the explicit bound of Gy\H ory and Yu~\cite[Theorem 1]{GY36}.
This separates the finite test from the asymptotic estimate.

\section[One support for all number fields]{One sparse set of denominators for all number fields}
\label{sec:fields88}

The quotient of a unit by a conjugate need no longer have
bounded rank when infinitely many of the inverted primes split.
Instead we interpolate the norm of a translate. Only finitely
many identities survive on the space of prime tuples at each
stage. Hilbert irreducibility then excludes new nonrational
values. We can even prescribe complete splitting in any one
finite Galois extension.

\begin{theorem}\label{th:fields88}
Given a computable nondecreasing unbounded function \(b\) on
\(\mathbb N\), one can construct an infinite recursive set \(S\)
of rational primes with
\[
       \#(S\cap[1,x])\le b(x),\qquad
       \sum_{p\in S}p^{-\epsilon}<\infty\quad(\epsilon>0).
\]
Optionally prescribe one conjugacy class in a fixed finite
Galois extension of \(\Q\) and require every prime in \(S\)
to be unramified with that Frobenius class.

Put \(R=\Z[S^{-1}]\). The following hold simultaneously for
every number field \(K\), of arbitrary finite degree \(d\),
with \(A_K=\mathcal O_K[S^{-1}]\).
\begin{enumerate}
\item For each program enumerating natural numbers on rational
tuples of any fixed positive length there is an integer polynomial
with two witnesses. On every \(R\subseteq D'\subseteq A_K\) it
represents the number of distinct outputs on inputs from \(R\),
with no solutions on the other inputs from \(D'\). All witnesses
are rational. The fibres at rational inputs in the ring are
smooth geometrically integral rational curves. More generally
one can prescribe any \(k\ge2\) witnesses, obtaining the same
counts on smooth geometrically integral rational hypersurfaces
at rational inputs in the ring. Every infinite subset of the
ring points in such a fibre is Zariski dense.
\item The conclusions of Theorem~\ref{th:compress87} hold on
\(A_K\) with \(d+1\) witnesses. In particular an arbitrary
finite system of integer polynomial equations can be replaced
by a single integer equation preserving the exact number of
witness tuples at each input. Its degree in the witnesses is
bounded independently of the system and of both arities for
fixed \(K\) and the given construction.
\end{enumerate}
The conversions are effective. The support is common to all
the fields, while the representing polynomials can depend
on the field.
\end{theorem}

\subsection{A height estimate for finitely many translates}

We use the interpolation method of Zhang and
Pasten~\cite{ZRad36,Pasten36} in the form proved in
Section~\ref{sec:smallrad36}. For a more general number field
claim see also T.~Tanaka's preprint
\href{https://hexagonmath.org/pdf/2612.02221v1}{\emph{An
Unconditional Sub-Exponential \(abc\) Inequality over Arbitrary
Algebraic Number Fields}}. The argument here needs neither
that claim nor a linear \(abc\) inequality.

\begin{lemma}\label{lem:heights88}
Fix \(K\) of degree \(d\), a finite set of at least \(d+1\)
distinct elements \(a\) of \(K\), and \(s\). Suppose all \(x-a\)
are nonzero and their finite divisors together are supported
above at most \(s\) rational primes at most \(X\). Then
the absolute logarithmic height of \(x\in K\) is at most
\(X^{o(1)}\), uniformly in these primes.
\end{lemma}

\begin{proof}
Use the absolute values of Theorem~\ref{th:cyclopair87},
normalised for the product formula. For a nonzero integral
ideal \(\mathfrak a\) write
\(L(\mathfrak a)=d^{-1}\log N\mathfrak a\).
Suppose along a sequence with \(W=\log X\to\infty\) that
\(H=h(x)\ge\exp(\epsilon W)\) for some \(\epsilon>0\).

At each archimedean embedding at most one of the shifts
can satisfy
\(
 |\sigma(x-a)|<c\max(1,|\sigma x|)
\)
for a sufficiently small fixed \(c>0\).
Indeed outside a fixed disc all the distances are large,
and inside it use the minimum spacing. Choose \(a\) avoiding
every such exception and choose a second shift \(a'\ne a\).
Put \(z_0=(x-a')/(a-a')\). Thus \(h(z_0)=H+O(1)\), and
\(1-z_0\) has finite positive valuation mass
\[
 \sum_{\mathfrak p}
       \max(0,\operatorname{ord}_{\mathfrak p}(1-z_0))
                          L(\mathfrak p)=H+O(1).
\]
This follows by computing the height of \(1/(1-z_0)\),
whose archimedean contribution is bounded. Allow also the
fixed primes in the shift differences.

Let \(h_K\) be the class number and \(\mu\) the number of
roots of unity in \(K\). Put \(z=z_0^{h_K\mu}\).
For each prime ideal in the divisor of \(z_0\) choose a
generator of \(\mathfrak p^{h_K}\) whose archimedean log
coordinates are \(O_K(1+L(\mathfrak p))\). This follows
by subtracting the weighted mean and reducing modulo the lattice
of ordinary units in the product formula hyperplane.
Together with fundamental units these give a list \(\alpha\)
of bounded length such that
\[
 z=\alpha^e,\qquad
 \sum_i h(\alpha_i)\ll W,\qquad
 \sum_i |e_i|h(\alpha_i)\ll H,\qquad
 H/W\ll A:=\max_i|e_i|\ll H .
\]
Indeed the contribution from the finite places satisfies
\[
 \sum |\operatorname{ord}_{\mathfrak p}(z_0)|L(\mathfrak p)
 \le 2h(z_0).
\] The remaining unit in the expression for
\(z_0^{h_K}\) has height \(O(H)\), so its coordinates in
the fixed unit lattice are \(O(H)\).
Raising to \(\mu\) removes the torsion. The lower bound
for \(A\) follows from \(h(z)=h_K\mu h(z_0)\).

Let \(C\ge1\) be fixed so large that the sum of
\(L(\mathfrak p)\) over the positive divisor of \(1-z_0\)
is at most \(CW\). Write
\[
 D_0=\lfloor H/(3CW)\rfloor,\qquad
 \mathfrak q_0=
   \prod_{\operatorname{ord}_{\mathfrak p}(1-z_0)>0}
   \mathfrak p^{\lfloor\operatorname{ord}_{\mathfrak p}(1-z_0)/D_0\rfloor}.
\]
Then \(L(\mathfrak q_0)\asymp W\) by the mass estimate
and rounding. All the \(\alpha_i\) are units at
\(\mathfrak q_0\) and \(z\equiv1\bmod\mathfrak q_0^{D_0}\).
The constants in these comparisons are independent of the
interpolation dimension \(m\) below.

Fix \(m\ge3\). For integers \(1\le j<\sqrt A\) round
\(je/A\) to an integral vector \(b(j)\). Group the errors
by boxes of side \(1/m\). Put
\[
 G=\min\{(\log A)/(4d),L(\mathfrak q_0)/2\}\gg_\epsilon W .
\]
For every \(j\) use all nonzero algebraic integers \(\rho\)
with every archimedean modulus at most
\(\exp(L(\mathfrak q_0)-G)\). By lattice counting there are
\(\gg_K N\mathfrak q_0\exp(-dG)\) choices. For fixed \(j\)
their products \(\rho\alpha^{b(j)}\) are distinct modulo
\(\mathfrak q_0\), by the norm bound on a difference.
Grouping also by this residue gives one box and residue
with a set \(J\) of \(\gg_m A^{1/4}\) distinct indices.

All the corrections in this group have the same ideal
\(\mathfrak g=(\rho,\mathfrak q_0)\).
Set \(\mathfrak q=\mathfrak q_0/\mathfrak g\).
Choose an integral ideal \(\mathfrak b\) of bounded norm
in the class of \(\mathfrak g\), coprime to \(\mathfrak q_0\).
Indeed one may fix in each class more pairwise coprime
representatives than the bounded number of primes in
\(\mathfrak q_0\), by ideal approximation.
Choose \(\gamma\) with \((\gamma)\mathfrak g=\mathfrak b\)
and every archimedean modulus
\(\ll_K\exp(-L(\mathfrak g))\), again by balancing with units.
After multiplying each correction by \(\gamma\), they are
integral, units at \(\mathfrak q\), and their products
with \(\alpha^{b(j)}\) agree modulo \(\mathfrak q\).
Their archimedean moduli are bounded by \(\exp(t)\) with
\[
             0\le t\le L(\mathfrak q)-G+O(1).
\]
In particular \(L(\mathfrak q)\gg_\epsilon W\).

Use the prime selection argument in the proof of
Lemma~\ref{lem:rad36} with \(D_0\) in place of its upper
endpoint \(d\). Indeed \(A/D_0=O(W)\),
\(\log D_0=O(\log A)\) and \(W=O_\epsilon(\log A)\), so
the same second moment excludes \(o(D_0/\log D_0)\) integers.
There is a prime \(D_0/4<q\le D_0\) such that the classes
\(qj/A\), \(j\in J\), meet every open arc of radius \(1/(4m)\).
Fix \(j_*\in J\). As there, choose \(j_i\in J\), \(0\le i<m\),
and put
\[
  \lambda_i=(j_i-j_*)/A,\qquad
  w_i=\alpha^{b(j_i)-b(j_*)},\qquad
  |\lambda_i-v_i/(mq)|\le1/(4mq),\qquad v_i\equiv i\bmod m.
\]
Here \(|v_i|\le mq/2\) for large \(X\).
Writing \(\rho_i,\rho_*\) for the corrected integers gives
\(\rho_i w_i\equiv\rho_*\bmod\mathfrak q\).

For clarity, the determinant estimate \eqref{eq:radheight36}
over \(K\) in this notation reads
\[
       \frac{L(\mathfrak q)-t}{2}
            \le \frac{h_*}{D}+\frac{t}{m+1}+O_m(1).
\]
Here \(D=(m+1)q,\ B=(m+2)q\), and \(h_*\) is the logarithmic
projective height of
\((z^u w^y)_{(u,y)\in\mathcal V}\) for the same evaluation
set with bound \(B\). To see this, use the rows of that proof
with \(b_{u,y}=z^{u+\lceil B/2\rceil}w^y\), without making
the vector primitive. The injectivity of rational evaluation
persists over \(K\) by rank, and row independence uses only
\(z\ne1\). At the primes of \(\mathfrak q\) the binomial row
subtraction gives divisibility by
\(\mathfrak q^{\sum_\beta(D-|\beta|)}\) with local unit
denominators. There the local maximum of the \(b_{u,y}\)
is one. At every other finite place the determinant is bounded
by this local maximum raised to the number of second rows.
At infinity use the same row estimates with the local
maximum, the bound \(\exp(t)\) on each correction, and
the normalised archimedean weights. The product formula for
the nonzero minor now gives precisely the displayed estimate.

On \(\mathcal V\) the range of \(u+\lambda\cdot y\) has
length at most four. Hence the exponent of each \(\alpha_i\)
has range of length at most \(4|e_i|+2B/m\) by the common
error box. Translating each exponent interval to start at
zero only rescales the projective vector. Therefore
\[
       h_*\le\sum_i(4|e_i|+2B/m)h(\alpha_i)
             \ll H+BW/m .
\]
Since \(H/q\ll W\), the determinant estimate gives
\(G/2\le C'W/m+O_m(1)\) with \(C'\) independent of \(m\).
Choosing \(m\) sufficiently large and then letting \(X\)
grow gives the required contradiction.
\end{proof}

\subsection{Specialising the norm polynomial}

For a finite set \(T\) of rational primes and fixed distinct
nonconstant linear polynomials \(g_i\in\Q[Z]\), let
\[
 \mathcal E_K(T)=
 \{x\in K:g_i(x)\in\mathcal O_K[T^{-1}]^\times
                         \text{ for all }i\}.
\]
We assume that the roots of the \(g_i\) are distinct.
With at least two tests this is an effectively enumerable
finite list, in the sense that one can compute the entire
list and stop. Indeed scale the first two values to give a
two-term unit equation after adjoining finitely many fixed
primes. Use \cite[Theorem~1]{GY36} and then test the original
conditions. No integrality condition on \(x\) is needed.

\begin{lemma}\label{lem:interpolate88}
Fix \(K,T\) and at least \(2d+1\) such tests, where
\(d=[K:\Q]\). Let \(L_1,\ldots,L_v\) be fixed pairwise
nonproportional nonconstant integral affine linear forms
in \(u\) independent variables. Consider integer tuples
\(\mathbf n\) in a box of side \(O(X)\) contained in
\([-CX,CX]^u\) for fixed \(C\), for which the values of
the forms are distinct positive primes outside \(T\).
Write \(T'=T\cup\{L_i(\mathbf n):1\le i\le v\}\).
Except for \(O(X^{u-1/2}\log X)\) tuples, every element of
\(\mathcal E_K(T')\setminus\mathcal E_K(T)\) is rational.
The constant can depend on all the fixed data.
\end{lemma}

\begin{proof}
Write \(g_i(Z)=c_i(Z-a_i)\). For a possible new element
\(x\) form the monic polynomial
\[
          P(Z)=N_{K/\Q}(Z-x)\in\Q[Z],\qquad \deg P=d.
\]
Each \(P(a_i)\) is \((-c_i)^{-d}\) times a rational
\(T'\)-unit. By Lemma~\ref{lem:heights88} all its prime
exponents are \(X^{o(1)}\) in absolute value. Indeed the
extra primes in the \(c_i\) are fixed, the number of primes
is bounded, and the logarithmic height of a norm is at
most \(d\) times that of its argument.

In each of the \(X^{o(1)}\) possible lists of signs and
exponents replace the new primes by the forms in independent
variables \(\mathbf t\). The resulting values \(F_i\) are
nonzero rational functions. Recover a monic degree \(d\)
polynomial \(\mathcal P(Z)\) over \(\Q(\mathbf t)\) from
the first \(d\) values, interpolating after subtracting
\(Z^d\). If any difference \(\mathcal P(a_i)-F_i\)
is nonzero in \(\Q(\mathbf t)\), its numerator has degree
\(X^{o(1)}\). The elementary polynomial grid bound excludes
at most \(X^{u-1+o(1)}\) tuples over all these lists.
Henceforth all equations are identities.

Only finitely many such \(\mathcal P\) can occur, independently
of \(X\). To prove this, take any \(d+1\) indices \(I\).
Interpolation of the leading coefficient gives
\[
               1=\sum_{i\in I}
              \frac{F_i}{\prod_{j\in I\setminus\{i\}}(a_i-a_j)}.
\]
Take a minimal subset of terms with sum one. The \(F_i\)
belong to a fixed finitely generated multiplicative group
in \(\Q(\mathbf t)\), generated by the forms, the old primes,
the \(c_i\) and minus one. Apply
\href{https://arxiv.org/pdf/math/0409604\#page=2}{Evertse,
Schlickewei and Schmidt, Theorem~1.1} over an algebraic
closure of this function field, using the direct product
of the group for the chosen terms. Minimality excludes
vanishing subsums. A single term is determined immediately.
Thus at least one \(F_i\) in every \(I\) belongs to a fixed
finite list, after union over the finitely many possible
subsets. At most \(d\) indices can be outside the list.
There remain enough values to interpolate \(\mathcal P\).
This argument requires no effective list of its possibilities.

Factor each of these finitely many polynomials over
\(K(\mathbf t)\). A factor of degree greater than one
can have a root in \(K\) after rational specialisation only
on a thin subset of \(\mathbb A^u(\Q)\). Here is the detail
necessary for rational parameters. For such a monic
irreducible factor substitute \(\sum_{\nu=1}^d y_\nu e_\nu\)
for \(Z\) in a rational basis of \(K\), and equate the
\(d\) coefficients to zero. Over \(\overline\Q\) the
embedding matrix is invertible, so off the poles the morphism
to the parameter space is finite, given after that change
of coordinates by the separate conjugate monic equations.
A dominating irreducible component over \(\Q\) of degree
one would give a root over \(K(\mathbf t)\). Thus each
dominating component has degree at least two, and the
remaining components have images in proper closed subsets.
One can discard the discriminant loci as well.
The integral thin set bound of S.~D.~Cohen in
\href{https://www.math.mcgill.ca/~darmon/pub/Articles/Serre/c.pdf\#page=42}
{Serre, \emph{Topics in Galois Theory}, Theorem~3.4.4}
gives the claimed error for this fixed finite union.

A linear root \(y\in K(\mathbf t)\) belongs to
\(K[\mathbf t,1/\prod_j L_j]\) by normality, since
\(\mathcal P\) is monic there. Each \(y-a_i\) is a unit
of this ring, as it divides the unit \(\mathcal P(a_i)\).
By unique factorisation it is a constant from \(K^\times\)
times a product of integral powers of the rational forms.
If \(y\) is nonconstant, two distinct translates are
linearly independent over \(K\). Their difference is a
nonzero rational constant. Expressing this difference in
the two rational products forces both scalar coefficients
to be rational, by comparison in a rational basis of \(K\).
Consequently \(y\in\Q(\mathbf t)\).
For the finitely many constant roots, an element outside
\(\mathcal E_K(T)\) either fails a nonvanishing test or
requires a fixed prime outside \(T\). A form taking that
fixed value accounts for \(O(X^{u-1})\) tuples. This
proves the lemma.
\end{proof}

\subsection{Prime choices for countably many fields}

We construct the support in Theorem~\ref{th:fields88}.
We give the first assertion with any prescribed \(k\ge2\)
witnesses, retaining the geometric conclusions of
Theorem~\ref{th:fields87}. The extra weights below ensure
that the individual coordinates can be recovered when
there is more than one of them.

Use the rational part of the construction in
Section~\ref{sec:fields87}, with \(n_0=1\), so
\(|\mathcal A|=6\) and \(|\mathcal B|=5\).
We do not use Lemma~\ref{lem:rational86}.
For the optional Galois condition choose \(f\) and the
class modulo \(f\) from the maximal abelian subextension
of the prescribed extension, using the restriction of
the given conjugacy class. In the absence of any prescription
take the trivial extension. Fix an odd integer \(c>1\)
in this class and \(u_0>\nu_2(c^2-1)\).
Include \(2^{u_0}\) in \(\Delta\), requiring
\(\rho\equiv c\bmod 2^{u_0}\) as in Remark~\ref{rem:classes87}.
The primes \(l,\beta,q\) can be chosen as before.

Fix a computable strictly increasing sequence of primes
\(p_j\) for \(j\ge1\), prime to \(\Delta C_0\), with
\[
 p_j>\max\left(2^{(j!)^2},\, 100(j+1)(j!+1)^2,\,
                        6\cdot 3^{j!}+1\right).
\]
None will be inverted. With \(m=k-1\) and \(r\) arguments
use
\[
 D=D_{k,r}=2l\varphi(\Delta)\prod_{j\le k+r}(p_j-1),
 \qquad M=M_{k,r}\equiv0\bmod D,\qquad
 M>m|\mathcal A|+r|\mathcal B|+1,
\]
taking the least such positive \(M\).
These numbers are defined for every arity before any search.

Let \(\mathbf c\) be the original vector of weights of length
\(m\). Take the \(m\) rows
\[
  \mathbf c,\quad
  \mathbf c+4(\mathbf e_i-\mathbf e_m)\qquad(1\le i<m)
\]
in this order. They form a basis over \(\Q\), since the
differences span the hyperplane of row sum zero. Each has
sum one and every entry is nonzero of absolute value at
most six. Assign one row \(\mathbf c_h\) to each argument
position \(h\), by a fixed computable rule depending on
\(k,r\) specified below. Replace \(w\) in \(Y_{h,a}\) by
\(w_h=\mathbf c_h\cdot\mathbf x\) in \eqref{eq:fields87},
with the same labels \(L_j=L(k,r,i,j)\) and coefficients
\(C_h,H\).

\paragraph{The rational construction with these parameters.}
We record the checks needed to reuse the proof. In
\eqref{eq:forms87} use \(\mathbf c_h\cdot\mathbf A\)
in the forms indexed by \(h\).
The local checks use equal coordinates and therefore only
row sums. The extra affine forms in Lemma~\ref{lem:identities87}
are still normalised at the all-ones point and have slope
orders \(M^h\) in every coordinate at \(q\). Their leading
parts have the same Gauss valuations and every extra form
involves every coordinate. In particular on fixing a coordinate
to a shift, the two-variable case leaves a linear form with
root of order \(-M^h\) at \(q\). In one variable the row is
unchanged. These are exactly the properties used to prove
that lemma. In the comparison for a mixture of old and new
entries, an extra numerator with one active coordinate still
has root of order \(-M^h\), since the remaining entries are
integral at \(q\). With two or more active coordinates it
cannot be a coordinate factor. Proportionality to a new extra
form thus forces all coordinates to be active. Normalisation
and the slope orders identify \(h\), hence also its row,
so comparison of the lists of slopes recovers the arguments
as before. The bound \eqref{eq:height87} uses \(H\), which
is unchanged except for the larger exponent. Its constants
still depend only on the fixed data and \(k,r\). This matters
when testing all old entries, since a label read from an
entry can give an arbitrarily large arity.

\paragraph{Additional restrictions on the primes.}
At stage \(n\ge1\), before choosing a block, activate a new
index \(j\ge n\), larger than all previously activated indices,
so large that \(p_j>P^{j!}\) for every prime \(P\) already
inverted. This is possible by the growth condition. From
then on, for this and each earlier active index \(j\),
require every new prime \(P\) to satisfy
\begin{equation}\label{eq:orders88}
          P\ne p_j,\qquad P^f\not\equiv1\bmod p_j
                              \quad(1\le f\le j!).
\end{equation}
The old primes already satisfy these conditions by the
choice of the index.

At \(p_j\) take all \(A_i\equiv Q_0\bmod p_j\), compatible
with \eqref{eq:residues87} since \(p_j\ne q\). The ratios
of the forms to \(Q_0\) reduce to
\(1,\ 1-a\ (a\in\mathcal A),\ d_h\ (1\le h\le r)\),
where \(d_h\) is the denominator used in \eqref{eq:forms87}.
All are nonzero since the old support avoids every \(p_j\).
For \(j\le k+r\) all \(d_h\) reduce to one, being \(D\)-th
powers. For \(j>k+r\) there are at most \(7+j\) ratios.
Each ratio excludes at most \(j!(j!+1)/2\) residues of
\(Q_0\) among the nonzero classes. The imposed size of
\(p_j\) gives a simultaneous choice. If a higher congruence
in \eqref{eq:residues87} is present, lift the ratios
accordingly. There are only finitely many active indices
at each step.

Consequently the prime count from \cite[Theorem~1.4 and
(1.15)]{FT50} used for \eqref{eq:forms87} still has order
at least
\[
       \frac{X^{m+1}}{(\log X)^{1+m|\mathcal A|+r|\mathcal B|}}
\]
up to a positive stage-dependent factor. In this application
neither the local factors nor the finite complexity check
requires a full cycle in the Galois group. Omit also every
tuple using an inactive \(p_j\). There are only \(O(\log X)\)
such values of size \(O(X)\), each costing \(O(X^m)\) tuples.
The other rational exclusions, including geometric avoidance,
are exactly those of Section~\ref{sec:fields87}.

\subsection{Admitting a field after the construction has started}

If \(m\mid r\), assign equal consecutive blocks of \(r/m\)
arguments to the \(m\) rows in turn. Otherwise use just
the first row. For a field \(K\) of degree \(d\), desired
arity \(t\ge1\) and witness count \(k\), use
\[
             r=m(t+1)(2d+1)
\]
argument positions. In each block divide the positions
into \(t+1\) groups of length \(2d+1\). The first group
in every block consists of zeros. In the first block put
the \(t\) arguments, each repeated throughout its own
remaining group. Fill all other groups with zeros.
This substitution uses only integer coefficients.

For each group \(I\) of positions in this prescription
keep the unit list with tests
\begin{equation}\label{eq:grouptests88}
           g_h(Z)=1+C_0q^{M^h} Z\qquad(h\in I).
\end{equation}
These have distinct rational roots. Before the prime search
at stage \(n\), activate the next triple \((K,t,k)\) in an
effective enumeration of all such data. For instance one
can enumerate fields by irreducible polynomials and transfer
results by the resulting isomorphisms. Compute all its group
lists on the old support. Record an integer \(B_{K,t,k}\ge0\)
larger than every order at every place above \(q\) of
every nonzero member of these finitely many lists. Orders
here are scaled to give \(q\) order one. Zero itself always
belongs to the lists.

In each subsequent prime search, including the current one,
require that none of the group lists for any active triple
acquire a new nonrational member. This is a finite test by
the effective unit equation. Apply Lemma~\ref{lem:interpolate88}
separately to each list with the new prime forms and \(u=m'+1\),
where \(m'\) is the number of active affine coordinates of
the request being processed. The total additional cost
\(O(X^{m'+1/2}\log X)\) is smaller than the prime count.
This argument does not require a uniform bound in the stage
or in the degree of the fields. In particular the finite
search still terminates. The scheduling and the lower cutoffs
of Theorem~\ref{th:fields87} give the claimed recursiveness,
sparsity and exact counts on rational inputs over \(R\).
Both activations advance even at a stage with no pending
request. Infinitely many requests are made, for example
by a program printing every natural number at argument zero.
Every element passing one of the fixed group tests over
\(A_K\) already passed at some finite stage, since the tested
units and their inverses have only finitely many denominators.

\begin{proof}[Proof of Theorem~\ref{th:fields88}]
For the desired program on \(t\) rational arguments use a
program on the \(r\) positions which reads the indicated
repetitions and copies the distinct outputs. Choose its
index \(i\) by computable padding so that
\[
               \min_j L(k,r,i,j)>B_{K,t,k}.
\]
For example one may include an ignored tag in every program
code from the start. Only finitely many indices can fail
the inequality by label injectivity. The old bound is
computable by running the construction up to the activation
of this triple. Its group tests do not involve \(i\).

Consider any solution over \(A_K\) with the indicated input
substitution. In a group with repeated argument \(t_*\)
and row product \(w_h=w_I\), the factors \(Y_{h,0}\)
are precisely the tests \eqref{eq:grouptests88} on
\[
                \xi_I=(w_I-1)(1+2qt_*)^D .
\]
At each place above \(q\), \(H\) is one modulo \(q\).
The unique least label in the expression
\[
               w_I-1=\Delta H\sum_j c_{hj}q^{L_j}(1+qZ_j)
\]
has a coefficient prime to \(q\), so
\(\operatorname{ord}(\xi_I)=1+\min_j L_j\).
In particular \(\xi_I\ne0\). It exceeds the old order
bound and must therefore be rational. The zero groups give
every row product \(w_I\) rational. Inverting the row matrix
gives every \(x_j\) rational. Dividing by the nonzero
\(w_I-1\) gives \((1+2qt_*)^D\in\Q\) for each argument.
The ratio of a conjugate of \(1+2qt_*\) to itself is a root
of unity congruent to one modulo \(q\) at all places over
\(q\) in the normal closure. Since \(q>2\), the norm of
its difference from one forces equality. Thus every input
lies in \(R\). Now \(H>0\) and the affine formulas recover
each \(Z_j\), and then \(V\), in \(R\). This proves the count
over every intermediate ring. The graph description, absence
of nonconstant images of the affine line and density of
every infinite subset of the ring points follow from the
rational construction. This proves (i), including the
variant with \(k\ge2\).

For (ii), choose an active index \(j\ge d\). In the pairing
theorem take \(n=j!\), \(b=3^n\) and the outer exponent
\(\ell=p_j^{n+1}\). The size of \(p_j\) ensures
\eqref{eq:reserve87}. Condition \eqref{eq:orders88} gives
the odd part of \eqref{eq:psupport87} at every place over
the support in every field of degree at most \(n\).
As \(P\equiv c\bmod 2^{u_0}\) on \(S\), the orders
\(\nu_2(P^f-1)\) for \(1\le f\le n\) are at most
\(\nu_2(c^2-1)+\lfloor\log_2 n\rfloor\), by the lifting
formula. Increase the two-primary exponent of the pairing
accordingly. No prime over three has been inverted.
Theorem~\ref{th:cyclopair87} now gives a pairing on the
normal closure of \(K\), which has degree at most \(d!\).
In particular \eqref{eq:fieldgenerated87} applies.

There is one further issue in using the count-preserving
argument. The prime \(l\) in the unit construction was chosen
before the fields were enumerated. For the finite list of
source fields in Lemma~\ref{lem:branch87} choose the integral
primitive generators with disjoint conjugate sets. Take an
integer \(e\ge1\) so large that no two distinct conjugates
on this list agree modulo \(l^e\) in the localised normal
closure. For instance take \(e\) larger than the order at
\(l\) of the discriminant of the product of their minimal
polynomials. Replace the branch equation by
\[
                        (V-\theta_M)U-l^e=0 .
\]
Here use the padded polynomial in (i) for \(k=2\) over
the target field \(K\), after substituting the arguments
of Lemma~\ref{lem:branch87}. On every conjugate branch
\(U\equiv1\bmod l\) by the multiples of \(\Delta\) in
\eqref{eq:fields87}. As \(U\mid l^e\), this already makes
\(U\) a unit. It follows that \(V\) selects precisely one
conjugate modulo \(l^e\). The Galois argument in that lemma
forces the selected embedding to land in \(K\), and replacing
\(V\) by \(1/U\) is bijective on that branch with inverse
\(V=\sigma(\theta_M)+l^e/U\).

The rest of the proof of Theorem~\ref{th:compress87} applies
unchanged. In particular the orbit representatives of
generating pairs account for exact multiplicities.
A universal program with one index argument suffices after
pairing the free inputs. Its padded arity and the bound used
to choose its program label are fixed before specialising
the index, so the degree in the witnesses is bounded as
asserted. The finitely many source fields and the numbers
of their embeddings depend only on \(K\).
\end{proof}

For instance take \(K=\Q(\sqrt2,\sqrt3)\) and require all
inverted primes to split completely there. Its group is
the Klein four group, so it has no inert rational prime.
Five witnesses suffice for the exact conversion on \(A_K\),
and the same support gives three witnesses on each of its
quadratic subfields. The support is an infinite set chosen
by this construction. This does not settle the corresponding
variable bounds for rings of integers with no primes inverted.

The script \path{verification88/fields88.py} computes \(81\)
quartic norm polynomials in this biquadratic field by two
successive quadratic norms and by multiplication matrices.
It checks \(10206\) leading-coefficient identities on nine
nodes, as well as the weight matrices through size ten.
For an example of embedding separation it uses
\(11\sqrt2,11\sqrt3\). All four conjugates agree modulo
eleven and are distinct modulo \(11^2\). It also checks
the order restrictions at two sample auxiliary primes.
These are finite arithmetic checks of the ingredients.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}